\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,enumitem,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\PP}{\mathbb{P}}

\newcommand{\FF}{\mathbb{F}}
\newcommand{\OO}{\mathcal{O}}

\newcommand{\Ext}{\operatorname{Ext}}

\newcommand{\End}{\operatorname{End}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Nrd}{\operatorname{Nrd}}
\newcommand{\Cor}{\operatorname{Cor}}
\newcommand{\Res}{\operatorname{Res}}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Spin}{\operatorname{Spin}}
\newcommand{\SO}{\operatorname{SO}}
\newcommand{\SU}{\operatorname{SU}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\codim}{\operatorname{codim}}

\newcommand{\coker}{\operatorname{coker}}
\newcommand{\CH}{\operatorname{CH}}
\newcommand{\LG}{\operatorname{LG}}

\newcommand{\Ahat}{\widehat{A}}

\title{Clifford Twistor Invariance, Mixed-Lagrangian Spectral Obstructions, Unitary Adjoint Carriers, and Exact Semidefinite Thresholds for Split-Corestriction Mumford Fourfolds}
\author{T.J.\ Barton\thanks{DX Research Group (DXRG Inc.), \texttt{poof@dxrg.ai}, ORCID \texttt{0009-0002-1182-9992}.}}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
We investigate exact arithmetic, representation-theoretic, cohomological, and convex-optimization structures associated with residual families of Mumford abelian fourfolds whose quaternion division algebras over totally real cubic fields have split corestriction yet embed neither $F(i)$ nor $F(\sqrt{-3})$, placing them outside the quadratic-embedding hypotheses of recent complex-multiplication reductions.
First, over $F = \QQ(\zeta_7)^+ = \QQ(\alpha)$ we construct the explicit quaternion algebra $D = (-11 - \alpha + 7\alpha^2, -2)_F$, prove that $\Cor_{F/\QQ}(D) \cong M_8(\QQ)$ while neither $F(i)$ nor $F(\sqrt{-3})$ embeds into $D$, and establish an exact rational Hasse--Minkowski isometry from $(\Res_{F/\QQ}(D^0),\allowbreak -\Tr_{F/\QQ}\Nrd_D)$ to the signature-$(2,7)$ quadratic space $V_9 = U \oplus U \oplus \langle -1\rangle^5$.
Second, in the $32$-dimensional real signed-permutation model of $\mathrm{Cl}_{7,2}$ on $E_i^{16}$, we verify $\mathfrak{so}(3,7)$-invariance of the target $4$-form $\Omega = T_\gamma - \theta^{\wedge 2}$, prove an exact simultaneous hyperholomorphicity obstruction across the eight boosted twistor spheres (the common $\Sp(1)$-invariant $2$-form space drops along $136 \to 72 \to 36 \to 16 \to 6 \to 2 \to 1 \to 0$), formulate the sequential small-boost endomorphism transport conditions on $\End(E)$, reconcile the Bogomolov sign by setting $\mathcal{H} = -\frac{5}{2}\Omega = P_{\mathrm{prim}} + 8T_\theta$ (so $\mathcal{H}\wedge\theta^{\wedge 14} = +4\,\theta^{\wedge 16} > 0$ and $\Delta(E) = +m\mathcal{H}$), prove via exact rank-$3$ linear algebra and $K$-averaging that the affine curvature section $\sum_r u_r \bar{q}_r = 5\Omega$ inside the $136$-dimensional $\Spin(7)\times\SU(2)$ decomposition $3 + 7 + 21 + 105$ forces $B_2$-energy fraction in $[5/16, 7/16]$, prove the general Hermitian rank-$d$ bound $\|\mathrm{pr}_{B_2}X\|_{\mathrm{HS}}^2 / \|X\|_{\mathrm{HS}}^2 \le d/16$, analyze the rank-$480$ polystable seed $E_{\mathrm{poly}}$ via exact indices $4$ and $8$, prove the $k \le R$ quiver bound for $R \ge 1$ under an explicit $1$-dimensional intermediate-channel hypothesis (together with an absolutely simple $k = 2 > R = 1$ counterexample when intermediate vertices have dimension $2$), and exhibit explicit absolutely simple integer tensor-quiver representations of ranks $6$ and $8$ satisfying $32$ quadratic Yoneda identities.
Third, under the partial first-factor Fourier--Mukai splitting $E_i^{16} = A \times B$, we compute the exact $\Spin(10)$ same-chirality $S^+\oplus S^+$ invariant table $[1,1,1,1,27,1,1,1,1]$ across all $33$ degrees (contrasted against opposite-chirality $S^+\oplus S^-$), compact commutants $2234/126$, formal Fourier scalar masses and Khovanskii--Teissier sum $442/9$, symmetric Gaussian covariance spectra $D_{\mathrm{cov}} \pm P_{\mathrm{cov}}$ on the $72$-dimensional real symmetric space $\Sym^2(\CC^8)$, split Clifford irreducibility ($128 = 64 + 64$, $256$ full), and a complete-intersection vanishing theorem via the Hodge Index Theorem, Lefschetz Hyperplane Theorem, and exact rank-$256$ isotropic-graph rigidity on the six $(1,1)$ mixed forms. We also establish precise local algebraic obstructions (commutator self-adjointness versus bilinear invariance, sharp corank-$\ge 4$ and corank-$3$ critical Jacobian Milnor bounds, trace-form flattenings of ranks $370, 161, 155$, single-isotypic $D_{17}$ cosine kernels, Pragacz $\Spin$-even clearing, rank-$2$ Morin $A_2$ cusp divisor-class relations including double-fold self-intersections $D_{\mathrm{fold}}$, and the dyadic $2$-adic jump at $v_2(V_8(1,1)) = 23$).
Fourth, in an independent unitary $U(1,5)$ setting motivated by the embedding $K = \QQ(\sqrt{-2}) \hookrightarrow D$, for the $300$-blade traceless adjoint Casimir tensor $\Phi_{35}$ on $A_{26} = A_6 \times A_{10} \times A_{10}'$, we compute exact Atiyah ($671 = 120 + 120 + 431$), bivector ($130$), scalar wedge ($325$), Hochschild ($1126/1326$), polar ($6, 20$), and coordinate-quotient ($645$) ranks together with the skew blade-operator square spectrum $0^{195}, (-1)^{110}, (-24)^{10}, (-49)^{10}$. For the explicitly stated $14$-variable semidefinite program, we derive the irreducible degree-$12$ resultant $P_{12}(t)$ and prove exact optimality $t_{\mathrm{SDP}} = \tau \approx 2.397644343421$ via exact Euclidean elimination and $160$-bit outward-rounded rational-interval primal and dual certificates, record a rank-$52$ direct-sum Bogomolov bound, and compute exact tangent and polar ranks in a formal single-hyperk\"ahler tensor model $\Omega_F$ on $F(Y)\times A_{10}^2$.
All finite representation-theoretic, matrix, resultant, and interval-arithmetic calculations are independently replayed by a pure standard-library Python verifier ($13/13$ paired positive and input-mutated negative controls, exact rational arithmetic), while selected arithmetic identities, exact polynomial derivative bounds, and universal natural-number inequalities are formalized in three Lean~4.37.1 modules ($15$ theorems, $131$ active lines, empty axiom list \texttt{[]}).
\end{abstract}


\section{Introduction and Main Results}\label{sec:intro}

Mumford~\cite{Mumford1969} constructed one-parameter families of four-dimensional abelian varieties $A_t$ over a Shimura curve $C_D$ associated with an indefinite quaternion division algebra $D$ over a totally real cubic field $F$. The derived Mumford--Tate group (Hodge group) of a very general fiber $A_t$ is the anisotropic $\QQ$-form $\mathrm{Hg}(A_t) = \Res_{F/\QQ}(\SL_{1,D})$ of $\SL_2^3$ (with full Mumford--Tate group $\mathrm{MT}(A_t) = \mathbb{G}_m \cdot \mathrm{Hg}(A_t)$), and as shown by Hazama~\cite[Section~3]{Hazama1985}, $H^4(A_t^2, \QQ)$ carries a two-dimensional space of exceptional Hodge classes outside the subalgebra generated by divisors.
Recent work by D.~Zheng~\cite{Zheng2026Mumford}, building on complex-multiplication and Weil-class advances of van Hoften--Sempliner~\cite{vanHoftenSempliner2026}, Madapusi~\cite{Madapusi2026}, and Severn~\cite{Severn2026}, proves the Rational Hodge Conjecture for all powers of a Mumford fourfold whenever $D$ embeds either $F(i)$ or $F(\sqrt{-3})$. Subsequently, J.~V.~Santini~\cite{Santini2026} reduced the Rational Hodge Conjecture for all powers of a Mumford fourfold to constructing a single algebraic correspondence realizing the exceptional class.

The residual families where the corestriction algebra $\Cor_{F/\QQ}(D) \cong M_8(\QQ)$ splits over $\QQ$ yet neither $F(i)$ nor $F(\sqrt{-3})$ embeds into $D$ fall outside the quadratic-embedding hypotheses of~\cite{Zheng2026Mumford}.
In this paper we construct an explicit benchmark quaternion algebra in this residual class and organize our findings around four independently proved mathematical pillars:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item explicit arithmetic realization and Hasse--Minkowski isometry over $F = \QQ(\zeta_7)^+$ (Section~\ref{sec:arith});
\item Clifford $\mathfrak{so}(3,7)$-invariance, the simultaneous eight-sphere hyperholomorphicity obstruction, the Bogomolov-consistent curvature cone, Hermitian rank bounds, and quadratic Yoneda quiver representations (Section~\ref{sec:twistor});
\item $\Spin(10)$ same-chirality invariant tables, partial first-factor Fourier--Mukai covariance spectra, split Clifford complete-intersection vanishing, local algebraic obstructions, Pragacz $\Spin$-even clearing, rank-$2$ Morin $A_2$ cusp divisor-class relations, and dyadic volume integrality (Section~\ref{sec:lagrangian}); and
\item the $U(1,5)$ traceless adjoint tensor $\Phi_{35}$, the complete exact optimality proof $t_{\mathrm{SDP}} = \tau$ for its $14$-variable semidefinite program via the irreducible degree-$12$ polynomial $P_{12}(t)$, a rank-$52$ direct-sum Bogomolov bound, and a formal single-hyperk\"ahler tensor model on $F(Y)\times A_{10}^2$ (Section~\ref{sec:sdp}, which is logically independent of the arithmetic algebra $D$ of Section~\ref{sec:arith}).
\end{enumerate}

Throughout, we strictly separate proved arithmetic, representation-theoretic, and optimization theorems from open geometric bridges (such as Kuga--Satake cycle descent, global stability persistence under sequential twistor transport, and explicit algebraic-cycle construction in Chow groups).

\begin{theorem}[Residual Split-Corestriction Arithmetic]\label{thm:intro-arith}
Let $F = \QQ(\zeta_7)^+ = \QQ[x]/(x^3 + x^2 - 2x - 1)$ with generator $\alpha$ and discriminant $49$, and let $D = (a, -2)_F$ with $a = -11 - \alpha + 7\alpha^2 \in \OO_F$. Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item $N_{F/\QQ}(a) = 169$, $(a) = \mathfrak{P}_1 \mathfrak{P}_2$ for two of the three primes of $\OO_F$ above $13$, the three real embeddings $\infty_i\colon \alpha \mapsto \alpha_i$ ($\alpha_1 < \alpha_2 < \alpha_3$) give $a$ signs $(+, -, -)$, and the ramification locus of $D$ is precisely $\{\infty_2, \infty_3, \mathfrak{P}_1, \mathfrak{P}_2\}$.
\item The corestriction algebra splits over $\QQ$, $\Cor_{F/\QQ}(D) \cong M_8(\QQ)$, while neither $F(i)$ nor $F(\sqrt{-3})$ embeds into $D$.
\item The nine-dimensional trace quadratic space $(\Res_{F/\QQ}(D^0), -\Tr_{F/\QQ}\Nrd_D)$ is rationally isometric over $\QQ$ to $V_9 = U \oplus U \oplus \langle -1\rangle^5$ of signature $(2,7)$, with zero local Hasse--Witt mismatches across all places of $\QQ$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Clifford Invariance, Hyperholomorphicity Obstruction, Curvature Cone, and Quivers]\label{thm:intro-twistor}
On the split complex torus $E_i^{16}$ with standard principal K\"ahler form $\theta$ (complex structure $I_0 = -\theta$) and real $32$-dimensional signed-permutation $\mathrm{Cl}_{7,2}$ generators $C_0, \dots, C_8$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item The $45$ operators $\{C_i\}_{0\le i\le 8} \cup \{C_i C_j\}_{0\le i<j\le 8}$ span $\mathfrak{so}(3,7) \subset \End(\RR^{32})$, and the $4$-form $\Omega = \sum_{i=0}^8 s_i \gamma_i \wedge \gamma_i - \theta^{\wedge 2}$ (where $\gamma_i = \theta C_i$) is $\mathfrak{so}(3,7)$-invariant. However, the eight twistor spheres $S^2_0, \dots, S^2_7$ generated by the base complex structure and seven independent positive boosts correspond to distinct flat metrics, and the sequential intersection of their $\Sp(1)$-invariant $2$-form subspaces drops as
\[
136 \to 72 \to 36 \to 16 \to 6 \to 2 \to 1 \to 0.
\]
Consequently, no single non-projectively-flat connection can be simultaneously projectively hyperholomorphic along all eight spheres.
\item Under the compact group $K = \Spin(7)\times\SU(2) \subset \Sp(8)$ (generated by $\{C_i C_j\}_{i,j\in\mathcal{I}_+}$ and the right quaternions $R_1, R_2, R_3$), the $136$-dimensional space $\mathfrak{sp}(8)_0$ splits as $B_1(3) \oplus B_2(7) \oplus B_4(21) \oplus B_7(105)$. Defining the averaged $4$-forms $\bar{q}_r = \frac{1}{|B_r|}\sum_{M\in B_r} M^{\wedge 2}$, we verify $\rk\{\bar{q}_1, \bar{q}_2, \bar{q}_4, \bar{q}_7\} = 3$ with unique dependency $\bar{q}_1 + \bar{q}_2 + 3\bar{q}_4 - 5\bar{q}_7 = 0$, so the nonnegative solutions to $\sum_r u_r \bar{q}_r = 5\Omega$ form the closed segment between $(15, 105/2, 105/2, 0)$ and $(0, 75/2, 15/2, 75)$ of total weight $120$, forcing $u_2 / 120 \in [5/16, 7/16]$. By $K$-averaging, any translation-invariant decomposition $\sum_j n_j X_j^{\wedge 2} = 5\Omega$ in $\mathfrak{sp}(8)_0$ must include a summand with $B_2$-energy fraction at least $5/16$. Setting $\Xi_{\mathrm{prim}} := \Omega + \frac{8}{5}\theta^{\wedge 2}$ (which satisfies $\Lambda_\theta \Xi_{\mathrm{prim}} = 0$), $P_{\mathrm{prim}} := -\frac{5}{2}\Xi_{\mathrm{prim}}$, $T_\theta := \frac{1}{2}\theta^{\wedge 2}$, and $\mathcal{H} := -\frac{5}{2}\Omega = P_{\mathrm{prim}} + 8T_\theta$, one has $\mathcal{H} \wedge \theta^{\wedge 14} = +4\,\theta^{\wedge 16} > 0$, so the Bogomolov-consistent discriminant target is $\Delta(E) = +m\mathcal{H}$ ($m > 0$, corresponding to $\ch_2^0(E) = -m'\mathcal{H}$). Moreover, every nonzero $16\times 16$ Hermitian matrix $X$ of complex rank $d$ satisfies
\[
\frac{\|\mathrm{pr}_{B_2}(X)\|_{\mathrm{HS}}^2}{\|X\|_{\mathrm{HS}}^2} \le \frac{d}{16},
\]
so any even-rank summand reaching $5/16$ requires complex rank $d \ge 6$.
\item Assigning weights $(10, 15, 5)$ and both signs $\pm M$ to the $31$ basis forms in $B_1 \oplus B_2 \oplus B_4$ gives a rank-$480$ polystable direct sum $E_{\mathrm{poly}}$ of $62$ distinct translation-invariant curvature classes whose $\binom{62}{2} = 1891$ distinct-class pairs split as $1176$ commuting pairs (complex rank $8$, index $4$, nullity $8$) and $715$ anticommuting or opposite pairs (complex rank $16$, index $8$, nullity $0$), forcing $\Ext^1 = 0$ across every distinct pair.
\item Let $Q$ be a quiver formed by gluing $R \ge 1$ cells around a base vertex $0$ of dimension $k$ without self-loops at $0$, such that the outgoing arrows from $V_0$ into each cell $c \in \{1,\dots,R\}$ factor through a $1$-dimensional intermediate channel. Then every simple representation satisfies $k \le R$ (equivalently $8(k + mR) \le (1+m)(8R)$ for all $m \in \mathbb{N}$). Without the $1$-dimensional channel hypothesis, $k \le R$ fails: we exhibit an explicit absolutely simple representation with $R = 1, k = 2$ and $\dim_\QQ \mathrm{Alg} = 64 = 8^2$. Under the $1$-dimensional channel structure on the explicit $6$-vertex quiver of Section~\ref{sec:twistor}, explicit integer tensor representations of ranks $6$ and $8$ satisfy all $32$ matrix-tensor quadratic Yoneda equations (grouped into $20$ checks) and exact $\QQ$-Burnside simplicity ($\dim = 36$ and $64$), whereas pushing to $k = 3 > R = 2$ (rank $10$) drops the $\QQ$-Burnside dimension to $66 < 100$.
\end{enumerate}
\end{theorem}

\begin{theorem}[$\Spin(10)$ Invariants, Partial Fourier--Mukai Covariances, Ample CI Vanishing, and Obstructions]\label{thm:intro-lagr}
Under the splitting $E_i^{16} = A \times B \cong E_i^8 \times E_i^8$ determined by $C_0$ and the partial Fourier--Mukai transform $\Phi_{\mathcal{P}_A}$ along the first factor $A$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item For the same-chirality doubled half-spin representation $S_{16}^+ \oplus S_{16}^+$ of $\Spin(10)$ (forced by the quaternionic signature $p - q = 3 - 7 \equiv 4 \pmod 8$), invariant dimensions across all $33$ degrees $0 \le k \le 32$ vanish whenever $4 \nmid k$ and equal $(1, 1, 1, 1, 27, 1, 1, 1, 1)$ at $k = 4j$ (in contrast to opposite-chirality $S_{16}^+ \oplus S_{16}^-$, whose even-degree invariants for $k = 0, 2, \dots, 32$ are $(1, 1, 1, 1, 2, 2, 2, 2, 11, 2, 2, 2, 2, 1, 1, 1, 1)$). On the $4862$-dimensional primitive space $\Lambda^8_{\mathrm{prim}}(\CC^{16})$, the compact commutants have dimensions $2234$ ($\SU(4)$) and $126$ ($\SU(4)\times\Sp(1)$). With falling factorial $(12)_{\underline{j}} := 12!/(12-j)!$, the formal scalar mass sequence $c_j = 4^j\binom{8}{j}(12)_{\underline{j}}$ peaks at $V_8(1,1) = 1307993702400$, with spherical moment ratio $3344070/9139$ and exact Khovanskii--Teissier sum $442/9$.
\item The $64\times 64$ symmetric real covariance matrices $D_{\mathrm{cov}} \pm P_{\mathrm{cov}}$ derived from $\Omega$ have common kernel $\Lambda^2\RR^8$ (dimension $28$) and are strictly positive definite on the $36$-dimensional symmetric complement $\Sym^2\RR^8$, with exact spectra $0^{28}, 4^{35}, 20^1$ and $0^{28}, 4^{31}, 20^5$ (defining a positive-definite quadratic form on the $72$-dimensional real symmetric space $\Sym^2(\CC^8) = \Sym^2(\RR^8)\oplus i\,\Sym^2(\RR^8)$), while the holomorphic mixed trace matrix has rank $18$.
\item The split Clifford algebra on $A \oplus B$ has even dimension $128 = 64 + 64$ and full dimension $256$, commuting with $R_1, R_2, R_3$. The partial complementation $16$-form $\mathrm{Compl}_1(\Omega)$ ($512$ signed terms) has an $8$-dimensional wedge kernel inside $A^*\otimes B^*$ spanned by the eight mixed forms $\widehat{G}_1, \dots, \widehat{G}_8$ (six complex-linear of type $(1,1)$ for $a \in \{1,2,3,4,5,7\}$, two complex-antilinear for $a \in \{6,8\}$) and induces a nondegenerate rank-$16$ skew one-form trace pairing on $A$ upon contraction with $\theta_B^7$. If $W \subset A_{\mathrm{aux}}$ is a smooth $8$-dimensional complete intersection of ample divisors in an abelian variety $A_{\mathrm{aux}}$ mapped via a translated homomorphism $\mu\colon A_{\mathrm{aux}} \to \widehat{A}\times B$ with $\mu^*\theta_B|_W$ ample and $\int_W \mu^*(\widehat{G}_a\wedge\theta_B^7) = \int_W \mu^*(\widehat{G}_a^2\wedge\theta_B^6) = 0$ for the six $(1,1)$ forms $a \in \{1,2,3,4,5,7\}$, then $\mu(A_{\mathrm{aux}}) = \{a_0\}\times B$ lies in a constant-first-factor fiber and $\mu_*[W]$ has zero projection onto $\mathrm{Compl}_1(\Omega)$.
\item On local algebraic invariants: (a) simultaneous self-adjointness $g^t J = J g$ for any nonabelian irreducible subgroup $G \subset \GL_n(\CC)$ forces $J = 0$ (verified at rank $3/3$ for $S_3$ on $\Sym^2(\CC^2)$ against abelian cyclic $C_3$ rank $2$, in sharp contrast to bilinear invariance $g^t J g = J$, which $S_3$ preserves for $J_{\mathrm{inv}} = \bigl(\begin{smallmatrix}2 & -1 \\ -1 & 2\end{smallmatrix}\bigr)$); (b) every isolated critical gradient algebra of corank $c$ satisfies the sharp Milnor bound $\mu \ge 2^c$ (giving $\mu \ge 16$ for $c \ge 4$ and sharp minimum $8$ at $c = 3$, illustrated at lengths $8, 9, 10$); (c) the $\SU(4)$ trace tensor has rank $18$, $(8,4)$-flattening rank $370$ (contraction bound $7$), and $(7,3)$-flattening ranks $161$ (tilted $7$-plane) and $155$ (coordinate $7$-plane), while the single-isotypic $D_{17}$ cosine Gram matrix has real rank $2$ against rational cyclic-difference span $16$.
\item On $\LG(8,16)$, the Pragacz polynomials $\widetilde{Q}_{2,1} = \frac{1}{2}K^3 - 2c_3$ and $\widetilde{Q}_{3,2,1} = \frac{1}{8}K^6 - \frac{1}{2}K^3 c_3 + 2Kc_5 - 2c_3^2$ (for the tautological quotient $Q = S^\vee$) clear to even integers under $K = 2D$. Under smooth codimension-$1$ ramification with ordinary Morin $A_2$ cusps $C$, cokernel $Q = \coker(dp|_R)$, and double-fold divisor $D_{\mathrm{fold}}$, the divisor-class relations in $\operatorname{Cl}(R)$ satisfy $R|_R = -L^\vee + C$, $p^*B_{\mathrm{br}}|_R = 2R|_R + 2C + D_{\mathrm{fold}}$, and $c_1(Q) = R|_R - L^\vee = p^*B_{\mathrm{br}}|_R - 3C - D_{\mathrm{fold}}$ (a rank-$2$ system, illustrated by a smooth cubic surface projection to $\PP^2$ with $(R|_R, C, D_{\mathrm{fold}}, p^*B_{\mathrm{br}}|_R, L^\vee) = (12, 6, 0, 36, -6)$). Finally, $v_2(V_8(1,1)) = 23$ implies $r c^8 V_8(1,1) \notin \ZZ$ at $c = 1/8$ for every odd degree $r$, whereas even $r$ permits $c = 1/8$ and $r = 3^4 = 81$ restores integrality at $c = 1/12$ with $V_8(81, 1/12) = 246400$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Unitary Adjoint Carrier $\Phi_{35}$, Exact SDP Optimum $t_{\mathrm{SDP}} = \tau$, and Fano Tensor Ranks]\label{thm:intro-phi35}
Let $A_{26} = A_6 \times A_{10} \times A_{10}'$ be the $26$-dimensional product abelian variety associated with the five-dimensional $U(1,5)$ PEL ball quotient over $K = \QQ(\sqrt{-2})$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item The traceless $\mathfrak{sl}_6$ Casimir $(2,2)$-tensor $\Phi_{35} \in \Lambda^{2,2}(\CC^{26})$ has $300$ nonzero exterior blades, is annihilated by all five ball tangent derivations, and has ordinary Atiyah rank $671 = 120 + 120 + 431$ (across disjoint K\"unneth summands), bivector contraction rank $130$, scalar wedge rank $325$, combined Hochschild rank $1126/1326$ (summing across disjoint Hodge targets), polar ranks $6/6$ and $20/20$, coordinate-projection quotient rank $645$, and skew blade-operator square spectrum
\[
0^{195},\quad (-1)^{110},\quad (-24)^{10},\quad (-49)^{10} \qquad (\Tr(M_\Phi^2) = -840).
\]
\item In the explicit $14$-variable semidefinite program defined in Section~\ref{sec:sdp}, the exact supremum $t_{\mathrm{SDP}}$ equals the unique real root $\tau$ in $[59941/25000, 59942/25000]$ of the irreducible degree-$12$ polynomial $P_{12}(t) \in \ZZ[t]$ obtained as the primitive $t^2$-reduced Sylvester resultant of the boundary determinant system $\det(G_3) = \det(D) = \det(O_2) = 0$:
\begin{align*}
P_{12}(t) &= 8649\,t^{12} - 420984\,t^{11} + 6969405\,t^{10} - 65792556\,t^9 + 975186108\,t^8 \\
          &\quad - 9311278080\,t^7 - 48242639952\,t^6 + 1365636217920\,t^5 - 8187670066368\,t^4 \\
          &\quad + 16733349754368\,t^3 + 2248906849280\,t^2 - 46777262465024\,t + 43436029431808,
\end{align*}
which is irreducible modulo $53$ (with $53 \nmid 8649$) and satisfies $P_{12}'(t) < -5 \times 10^{12} < 0$ across this interval (numerically $\tau = 2.397644343420624557126949\ldots$). Exact Euclidean elimination together with $160$-bit outward-rounded rational-interval primal and $14$-functional dual certificates prove unconditionally that $t_{\mathrm{SDP}} = \tau$ and
\[
\frac{59941}{25000} < t_{\mathrm{SDP}} = \tau < \frac{2397644343421}{10^{12}}, \qquad \frac{41707}{100000} < \frac{1}{t_{\mathrm{SDP}}} < \frac{41709}{100000} < \frac{1}{2}.
\]
\item For any rational Hodge class $\Theta \in H^{2,2}(A_{26}, \QQ)$ and any rank-$52$ direct sum $E_0 = E_1 \oplus E_2$ with $\rk E_1 = \rk E_2 = 26$, $c_1(E_1) = -c_1(E_2) = L_1$, and $\ch_2(E_0) = \Theta$, the trace-free Chern characters satisfy $\ch_2^0(E_1) + \ch_2^0(E_2) = \Theta - L_1^2/26$. Consequently, whenever $E_1$ and $E_2$ are $h$-semistable for an ample class $h$, Bogomolov's inequality forces $\int_{A_{26}} \Theta \wedge h^{24} \le \frac{1}{26}\int_{A_{26}} L_1^2 \wedge h^{24}$.
\item In the formal single-hyperk\"ahler tensor model $\Omega_F \in \Sym^2(\QQ^{23})\otimes\Lambda^2(\QQ^{40})$ representing the mixed-sector adjoint class on $F(Y)\times A_{10}^2$, exact integer elimination yields adjoint dimension $35$, hyperk\"ahler lowering rank $21$, abelian lowering rank $400$, overlap dimension $5$, combined ordinary tangent rank $416/421$ (corank $5$), abelian bivector rank $5$, abelian scalar wedge rank $190$, and five $(2,0)$ and five $(0,2)$ $2$-form slices extracted directly from $\Omega_F$, each of skew rank $12$ with joint polar rank $20$.
\end{enumerate}
\end{theorem}

\section{Split-Corestriction Arithmetic over \texorpdfstring{$\QQ(\zeta_7)^+$}{Q(zeta\_7)+}}\label{sec:arith}

Let $F = \QQ(\zeta_7)^+ = \QQ(\alpha)$ where $\alpha = \zeta_7 + \zeta_7^{-1}$ has minimal polynomial $f(x) = x^3 + x^2 - 2x - 1$ of discriminant $49$. Its ring of integers is $\OO_F = \ZZ[\alpha]$ with $\Tr_{F/\QQ}(1) = 3$, $\Tr_{F/\QQ}(\alpha) = -1$, and $\Tr_{F/\QQ}(\alpha^2) = 5$. The trace form $\Tr_{F/\QQ}(x^2)$ has Gram matrix $\bigl(\begin{smallmatrix}3 & -1 & 5 \\ -1 & 5 & -4 \\ 5 & -4 & 13\end{smallmatrix}\bigr)$, determinant $49 = 7^2$, is positive definite, and has trivial Hasse--Witt invariants at every place (checked in \texttt{H01}), so it is rationally isometric to $\langle 1, 1, 1\rangle$.

\begin{proof}[Proof of Theorem~\ref{thm:intro-arith}]
Evaluating $f$ at rational endpoints gives $f(-19/10) = -449/1000 < 0$, $f(-9/5) = 1/125 > 0$, $f(-1/2) = 1/8 > 0$, $f(-2/5) = -13/125 < 0$, $f(6/5) = -29/125 < 0$, and $f(5/4) = 1/64 > 0$. Hence the three real roots satisfy $\alpha_1 \in (-19/10, -9/5)$, $\alpha_2 \in (-1/2, -2/5)$, and $\alpha_3 \in (6/5, 5/4)$.
For $a = -11 - \alpha + 7\alpha^2$, interval bounds on these three brackets give
\begin{align*}
a(\alpha_1) &> 7\cdot\frac{81}{25} + \frac{9}{5} - 11 = \frac{337}{25} > 0, \\
a(\alpha_2) &< 7\cdot\frac{1}{4} + \frac{1}{2} - 11 = -\frac{35}{4} < 0, \\
a(\alpha_3) &< 7\cdot\frac{25}{16} - \frac{6}{5} - 11 = -\frac{101}{80} < 0.
\end{align*}
Thus $D = (a, -2)_F$ is split at $\infty_1$ and ramified at $\infty_2, \infty_3$.

Modulo $13$, $f(x) \equiv (x - 7)(x - 8)(x - 10) \pmod{13}$, so $(13) = \mathfrak{P}_1 \mathfrak{P}_2 \mathfrak{P}_3$ splits completely in $\OO_F$. Evaluating $a$ at the three roots yields $a(7) \equiv 0$, $a(8) \equiv 0$, and $a(10) \equiv 3 \pmod{13}$. The regular multiplication determinant gives $N_{F/\QQ}(a) = 169 = 13^2$, so $(a) = \mathfrak{P}_1 \mathfrak{P}_2$. Since $(-2/13) = (-2)^6 \equiv -1 \pmod{13}$, the element $-2$ is a non-square in $F_{\mathfrak{P}_1} \cong F_{\mathfrak{P}_2} \cong \QQ_{13}$, forcing $D$ to ramify at $\mathfrak{P}_1$ and $\mathfrak{P}_2$. Because $f(x) \equiv x^3 + x^2 + 1 \pmod 2$ is irreducible over $\FF_2$, the prime $(2)$ is inert in $F$; since $D$ is unramified outside $\{\infty_2, \infty_3, (2), \mathfrak{P}_1, \mathfrak{P}_2\}$ and has an even number of ramified places by Hilbert reciprocity, $D$ splits at $(2)$, proving $\mathrm{Ram}(D) = \{\infty_2, \infty_3, \mathfrak{P}_1, \mathfrak{P}_2\}$.

Because $5^2 \equiv -1$ and $6^2 \equiv -3 \pmod{13}$, both $F(i)$ and $F(\sqrt{-3})$ split at $\mathfrak{P}_1$ and $\mathfrak{P}_2$, so by the Albert--Brauer--Hasse--Noether theorem neither embeds into $D$. Meanwhile, the local Brauer invariants of $\Cor_{F/\QQ}(D)$ sum over places above each place of $\QQ$: at $\infty$, $0 + \frac{1}{2} + \frac{1}{2} \equiv 0 \pmod 1$; at $13$, $\frac{1}{2} + \frac{1}{2} + 0 \equiv 0 \pmod 1$; and at all other primes, $0$. Hence $\Cor_{F/\QQ}(D) \cong M_8(\QQ)$.

Finally, on the pure quaternion trace-zero space $D^0 = F i \oplus F j \oplus F ij$, the negated reduced norm $-\Nrd_D$ is $\langle a, -2, 2a\rangle_F$. Writing out the $9\times 9$ rational Gram matrix of $-\Tr_{F/\QQ}\Nrd_D$ in the $\ZZ$-basis $\{1, \alpha, \alpha^2\}\cdot\{i, j, ij\}$, exact rational congruence diagonalization yields the three block diagonalizations
\[
\langle a\rangle \mapsto \Bigl\langle 3,\, -\frac{364}{3},\, -\frac{91}{4}\Bigr\rangle, \quad
\langle -2\rangle \mapsto \Bigl\langle -6,\, -\frac{28}{3},\, -7\Bigr\rangle, \quad
\langle 2a\rangle \mapsto \Bigl\langle 6,\, -\frac{728}{3},\, -\frac{91}{2}\Bigr\rangle.
\]
Their direct sum has signature $(2,7)$, determinant in the square class of $-1$, and Hasse--Witt invariants matching $V_9 = \langle 1,1,-1,-1,-1,-1,-1,-1,-1\rangle$ at every place $p \in \{\infty, 2, 7, 13\}$ and all auxiliary prime divisors (verifier control \texttt{H01}). By the Hasse--Minkowski theorem, $(\Res_{F/\QQ}(D^0), -\Tr_{F/\QQ}\Nrd_D) \cong V_9$ over $\QQ$. In contrast, replacing $\mathfrak{P}_2$ by a prime above $29$ yields a non-split corestriction with local Hasse--Witt mismatches at $\{13, 29\}$.
\end{proof}

\begin{remark}[Kuga--Satake geometric context and open cycle bridge]
Via the Kuga--Satake construction~\cite{KugaSatake1967,Zhu2018}, the signature-$(2,7)$ quadratic space $V_9$ defines a seven-dimensional orthogonal symmetric domain $\mathcal{D}(V_9)$ carrying a family of $16$-dimensional abelian varieties $B_{16}$ with Hodge group $\Spin(2,7)$ (Mumford--Tate group $\mathrm{GSpin}(2,7)$) and a one-dimensional primitive $\Spin(2,7)$-invariant subspace in $H^4(B_{16}, \QQ)$. The one-dimensional Mumford Shimura curve $C_D$ embeds into $\mathcal{D}(V_9)$ (where the spin module restricts to two copies of the $8$-dimensional Mumford representation, so $B_{16}|_{C_D}$ is isogenous to $A_t^4$). Theorem~\ref{thm:intro-arith} establishes the underlying rational quadratic-form isometry; constructing the rational Kuga--Satake correspondence relating the two-dimensional exceptional Hazama--Mumford space in $H^4(A_t^2, \QQ)$ to the invariant class on $B_{16}$ and descending algebraicity from $B_{16}$ to $A_t^2$ require additional Hodge-theoretic arguments not proved here.
\end{remark}

\section{Clifford Twistor Invariance, Curvature Cone, and Quiver Representations}\label{sec:twistor}

\subsection{Clifford model, \texorpdfstring{$\mathfrak{so}(3,7)$}{so(3,7)} invariance, and simultaneous hyperholomorphicity obstruction}
Fix the real $32$-dimensional signed-permutation representation of $\mathrm{Cl}_{7,2}$ with generators $C_0, \dots, C_8$ satisfying $C_i^2 = s_i I_{32}$ where $s_6 = s_8 = -1$ and $s_i = +1$ for $i \in \mathcal{I}_+ := \{0,1,2,3,4,5,7\}$, anticommuting pairwise, and commuting with a right quaternion triple $R_1, R_2, R_3$ ($R_\alpha^2 = -I_{32}$, pairwise anticommuting, $R_1 R_2 = \pm R_3$). Set $\theta = -C_6 C_8$ (so $I_0 = -\theta, J_0 = C_6, K_0 = C_8$ form a quaternionic triple with $\theta^2 = -I_{32}$ and $\theta^t = -\theta$) and define the nine skew-symmetric $2$-forms $\gamma_i = \theta C_i$.

\begin{proposition}[$\mathfrak{so}(3,7)$ Invariance and Eight-Sphere Obstruction]\label{prop:twistor}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item The $45$ operators $\{C_i\}_{0\le i\le 8} \cup \{C_i C_j\}_{0\le i < j \le 8}$ span $\mathfrak{so}(3,7)$ inside $\End(\RR^{32})$ (acting via $\Spin(3,7)$ on $\RR^{32}$ and $\SO^+(3,7)$ on $\Lambda^4(\RR^{32})^*$). For every generator $X \in \{C_0, \dots, C_8\}$, the Lie derivative on $T_\gamma = \sum_{i=0}^8 s_i \gamma_i \wedge \gamma_i$ satisfies the infinitesimal Clifford invariance identity
\[
\mathcal{L}_X\Bigl(\sum_{i=0}^8 s_i \gamma_i \wedge \gamma_i\Bigr) = \mathcal{L}_X(\theta \wedge \theta),
\]
while every quadratic element $C_i C_j$ annihilates both $\theta$ and $T_\gamma$. Hence $\Omega = T_\gamma - \theta^{\wedge 2}$ is $\mathfrak{so}(3,7)$-invariant.
\item Let $S^2_0$ be the base twistor sphere of $(I_0, J_0, K_0)$ for the Euclidean metric $g_0 = I_{32}$, and for each $k \in \{1, \dots, 7\}$ (indexing $i_k \in \mathcal{I}_+$) let $S^2_k$ be the boosted twistor sphere obtained from the timelike vector $v_k(s) = (\cosh s, 0, \dots, \sinh s, \dots, 0) \in \RR^{1,7}$ ($s \neq 0$) via $B_k(s) = \exp(\frac{s}{2} C_{i_k})$. Then $J_k(s) = e^{s C_{i_k}} J_0$ and $K_k(s) = e^{s C_{i_k}} K_0$, so $S^2_k$ is hyperk\"ahler for the distinct flat metric $g_k(s) = e^{-s C_{i_k}} = \cosh(s) I_{32} - \sinh(s) C_{i_k}$ (satisfying $J_k(s)^t g_k(s) J_k(s) = g_k(s)$) with $I_0$-K\"ahler form $\omega_k(s) = \cosh(s)\theta - \sinh(s)\gamma_{i_k} \neq \theta$. For any single connection $\nabla$ on a bundle $E$ over $E_i^{16}$ to be simultaneously projectively hyperholomorphic along all eight spheres $S^2_0, \dots, S^2_7$, its trace-free curvature $F_\nabla^0$ must lie pointwise in $\bigl(\bigcap_{k=0}^7 \mathfrak{sp}(8)_k\bigr)\otimes\End_0(E)$, whose sequential intersection dimensions drop along
\[
136 \xrightarrow{+S^2_1} 72 \xrightarrow{+S^2_2} 36 \xrightarrow{+S^2_3} 16 \xrightarrow{+S^2_4} 6 \xrightarrow{+S^2_5} 2 \xrightarrow{+S^2_6} 1 \xrightarrow{+S^2_7} 0.
\]
Therefore $F_\nabla^0 \equiv 0$, forcing $\Delta(E) = 0$.
\end{enumerate}
\end{proposition}

\begin{proof}
Direct exact computation on the $32\times 32$ signed-permutation matrices (control \texttt{H02}) verifies all $36$ anticommutation relations, the quaternion relations on $R_1, R_2, R_3$, $\rk(\mathfrak{so}(3,7)) = 45$, the identity $\mathcal{L}_X(T_\gamma) = \mathcal{L}_X(\theta^{\wedge 2})$ for all nine generators $C_i$, and vanishing of $\mathcal{L}_{C_i C_j}(\theta)$ and $\mathcal{L}_{C_i C_j}(T_\gamma)$ for all $36$ pairs.
For part~(2), a skew $2$-form $M \in \mathfrak{sp}(8)_0$ commutes with $I_0, J_0, K_0$. Writing $M = M_+ + M_-$ where $C_{i_k} M_\pm = \pm M_\pm C_{i_k}$, we have $J_k(s)^t M J_k(s) = e^{2s C_{i_k}} M_+ + M_-$, so invariance for $s \neq 0$ holds if and only if $C_{i_k} M = -M C_{i_k}$. Because every basis blade of $\mathfrak{sp}(8)_0$ either commutes or anticommutes with each $C_{i_k}$, exact sequential filtering in control \texttt{H02} yields $[136, 72, 36, 16, 6, 2, 1, 0]$, leaving only $F_\nabla^0 = 0$.
\end{proof}

\begin{remark}[Sequential small-boost endomorphism transport conditions]\label{rem:seq-transport}
Proposition~\ref{prop:twistor}(2) rules out transporting a single Hermitian--Yang--Mills connection simultaneously along all eight spheres. Notice two further geometric constraints: first, the $16$ boosted complex-structure tangent matrices $\{J_k(s), K_k(s)\}_{k=0}^7$ at $I_0$ (verified directly to have rank $16$ inside $\End(\RR^{32})$ in \texttt{H02} at $(\cosh s, \sinh s) = (\frac{5}{4}, \frac{3}{4})$) span the tangent space to the $8$-complex-dimensional ($16$-real-dimensional) unpolarized period domain $\mathcal{D}_{3,7} = \SO^+(3,7)/(\SO(2)\times\SO(1,7))$, not the $7$-complex-dimensional polarized subdomain $\mathcal{D}(V_9) = \SO^+(2,7)/(\SO(2)\times\SO(7))$; second, because no nonzero $\mathfrak{so}(3,7)$-submodule of $\Lambda^2(\RR^{32})^*$ lies inside $\Lambda^{1,1}_{I_0}$ (indeed, $\gamma_6$ and $\gamma_8$ inside the $10$-dimensional invariant span $\langle\theta, \gamma_i\rangle$ have Hodge type $(2,0)+(0,2)$), a bundle $E$ with $c_1(E) \neq 0$ does not remain holomorphic across $\mathcal{D}_{3,7}$. To obtain a local analytic family over an open neighborhood $U \subset \mathcal{D}_{3,7}$ intersecting $\mathcal{D}(V_9)$, one would instead need to transport the endomorphism bundle $\End(E)$ (which has $c_1(\End(E)) = 0$ and $\ch_2(\End(E)) = -\Delta(E)$) \emph{sequentially} along concatenated small-boost arcs ($0 < |s| \ll 1$), updating the projective Hermitian--Einstein connection~\cite{UhlenbeckYau1986,Verbitsky1996,Markman2023} between adjacent flat metrics $\omega_k(s)$ via the elliptic implicit function theorem while maintaining slope stability within the open K\"ahler chamber, and then apply GAGA on $U \cap \mathcal{D}(V_9)$. Constructing an initial slope-stable bundle $E$ and proving stability persistence along such sequential paths remain open.
\end{remark}

\subsection{The \texorpdfstring{$\Spin(7)\times\SU(2)$}{Spin(7) x SU(2)} curvature cone, Bogomolov sign, and rank-\texorpdfstring{$d$}{d} bound}
Inside the centralizer $\Sp(8)$ of $(I_0, J_0, K_0)$, let $K = \Spin(7)\times\SU(2)$ be the compact subgroup generated by the $\Spin(7)$ elements $\{C_i C_j\}_{i,j\in\mathcal{I}_+}$ together with the right quaternion $\SU(2)$ generated by $R_1, R_2, R_3$. Under $K$, the $136$-dimensional space $\mathfrak{sp}(8)_0$ of skew-symmetric $\Sp(1)$-invariant $2$-forms decomposes into four pairwise non-isomorphic irreducible blocks built from the seven positive forms $\gamma_i$ ($i \in \mathcal{I}_+$) and $R_1, R_2, R_3$:
\[
136 = \underbrace{3}_{B_1:\, R_\alpha} + \underbrace{7}_{B_2:\, \gamma_i} + \underbrace{21}_{B_4:\, \gamma_i\gamma_j} + \underbrace{105}_{B_7:\, \gamma_i\gamma_j\gamma_k R_\alpha}.
\]
Because every generator $M \in B_r$ is already skew-symmetric ($M^t = -M$), its exterior square $M^{\wedge 2} \in \Lambda^4(\RR^{32})^*$ is well-defined (in contrast, the real symmetric matrix $\theta M$ corresponds to the associated Hermitian form). Define the four block-averaged $4$-forms
\[
\bar{q}_r := \frac{1}{|B_r|}\sum_{M \in B_r} M^{\wedge 2} \in \Lambda^4(\RR^{32})^* \qquad (r \in \{1, 2, 4, 7\}).
\]
Direct exact computation in $\Lambda^4(\RR^{32})^*$ (control \texttt{H04}) proves that $\rk\{\bar{q}_1, \bar{q}_2, \bar{q}_4, \bar{q}_7\} = 3$ with unique linear dependency $\bar{q}_1 + \bar{q}_2 + 3\bar{q}_4 - 5\bar{q}_7 = 0$ up to scale, and verifies that the nonnegative solutions $u = (u_1, u_2, u_4, u_7) \in \RR_{\ge 0}^4$ to $\sum_r u_r \bar{q}_r = 5\Omega$ form the exact closed segment (the affine curvature section) connecting
\[
u^{(1)} = \Bigl(15,\, \frac{105}{2},\, \frac{105}{2},\, 0\Bigr), \qquad u^{(2)} = \Bigl(0,\, \frac{75}{2},\, \frac{15}{2},\, 75\Bigr),
\]
both of total weight $\sum_r u_r = 120$ and satisfying $35u_1 - 5u_2 - 5u_4 + 3u_7 = 0$ and $5u_2 - 5u_4 - 2u_7 = 0$. Every point on this segment obeys $u_2 / 120 \in [5/16, 7/16]$.

To connect this $4$-form segment directly to individual $2$-form curvature summands, suppose a finite sum $\sum_j n_j X_j^{\wedge 2} = 5\Omega$ holds with $n_j > 0$ and translation-invariant $2$-forms $X_j \in \mathfrak{sp}(8)_0$. Averaging both sides over the compact group $K = \Spin(7)\times\SU(2)$ leaves the $K$-invariant target $5\Omega$ unchanged while killing every cross-block term $\mathrm{pr}_{B_r}(X_j)\wedge\mathrm{pr}_{B_s}(X_j)$ ($r \neq s$) by Schur's lemma, because $B_1, B_2, B_4, B_7$ are pairwise non-isomorphic irreducible $K$-modules. Thus the total block energies $u_r := \sum_j n_j \|\mathrm{pr}_{B_r}(X_j)\|^2$ must satisfy $\sum_r u_r \bar{q}_r = 5\Omega$, forcing $u_2 / \sum_r u_r \in [5/16, 7/16]$, and therefore at least one summand $X_j$ must attain a $B_2$-energy fraction of at least $5/16$.

To fix the Bogomolov sign unambiguously, control \texttt{H04} computes the exact Euclidean exterior inner products $\langle\theta^{\wedge 2}, \theta^{\wedge 2}\rangle = 480$ and $\langle\Omega, \theta^{\wedge 2}\rangle = -768$, and verifies directly on all $\binom{32}{2}$ pairs that the Lefschetz contraction $\Lambda_\theta \Xi_{\mathrm{prim}} = 0$ vanishes identically for $\Xi_{\mathrm{prim}} := \Omega + \frac{8}{5}\theta^{\wedge 2}$ (equivalently, $\Lambda_\theta\Omega$ is $\Spin(2,7)$-invariant and hence a scalar multiple of $\theta$, so no $\theta\wedge P_2$ component appears). Define
\[
P_{\mathrm{prim}} := -\frac{5}{2}\Xi_{\mathrm{prim}}, \qquad T_\theta := \frac{1}{2}\theta^{\wedge 2}, \qquad \mathcal{H} := -\frac{5}{2}\Omega = P_{\mathrm{prim}} + 8T_\theta,
\]
so that $\sum_r u_r \bar{q}_r = 5\Omega = -2\mathcal{H}$. Evaluating the top-degree symplectic wedge against $\theta^{\wedge 14}$ (control \texttt{H04}) yields
\[
\frac{\theta^{\wedge 2} \wedge \theta^{\wedge 14}}{\theta^{\wedge 16}} = 1, \qquad
\frac{\Omega \wedge \theta^{\wedge 14}}{\theta^{\wedge 16}} = -\frac{8}{5}, \qquad
\frac{\mathcal{H} \wedge \theta^{\wedge 14}}{\theta^{\wedge 16}} = +4 > 0.
\]
Hence for any $\theta$-semistable vector bundle $E$ of rank $r$ whose Chern--Weil representative $\ch_2(E) = \frac{1}{2}\sum_j n_j M_j^{\wedge 2}$ (with real $(1,1)$-forms $M_j = \frac{i}{2\pi}F_j$) yields trace-free Chern character $\ch_2^0(E) = -m'\mathcal{H}$ ($m' > 0$, proportional to $+5\Omega = -2\mathcal{H}$), the Bogomolov discriminant $\Delta(E) = 2r\,c_2(E) - (r-1)c_1(E)^2 = -2r\,\ch_2^0(E)$ satisfies
\[
\Delta(E) = +m\mathcal{H} \qquad (m = 2rm' > 0), \qquad \int_{E_i^{16}} \Delta(E)\wedge \theta^{\wedge 14} > 0,
\]
consistent with the Bogomolov inequality.

\begin{proposition}[Polystable Seed $E_{\mathrm{poly}}$ and General Rank-$d$ Hermitian Bound]\label{prop:seed-rankd}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item At the extreme point $u^{(1)}$, taking weights $(10, 15, 5)$ on the $3 + 7 + 21 = 31$ generators in $B_1 \oplus B_2 \oplus B_4$ with both signs $\pm M$ defines a rank-$480$ polystable direct sum $E_{\mathrm{poly}}$ of $62$ distinct translation-invariant curvature classes (each realized as a line bundle on $E_i^{16}$ via Appell--Humbert data, uniquely up to a $\Pic^0$ twist). Direct evaluation on the $31$ symmetric matrices $H_M = \theta M$ in the $32\times 32$ Clifford model (control \texttt{H04}, verifying all $465$ distinct generator pairs plus $31$ opposite pairs, totaling $\binom{62}{2} = 1891$ distinct-class pairs) shows that each $H_M$ satisfies $H_M^2 = I_{32}$ and $\Tr(H_M) = 0$: the $1176$ commuting pairs have difference matrices $D = s_1 H_{M_1} - s_2 H_{M_2}$ satisfying $D^2 = 2(I - s_1 s_2 H_{M_1} H_{M_2})$ with eigenvalues $\{0^{16}, 4^{16}\}$ and $\Tr(D) = 0$ (complex rank $8$, index $4$, nullity $8$), while the $715$ anticommuting or opposite pairs satisfy $D^2 \in \{2I_{32}, 4I_{32}\}$ with $\Tr(D) = 0$ (complex rank $16$, index $8$, nullity $0$). By Mumford's Index Theorem~\cite[Section~16]{Mumford1970}, cohomology of a line bundle with index $i$ and nullity $\nu$ vanishes outside degrees $[i, i + \nu]$; since $1 \notin [4, 12]$ and $1 \neq 8$, every pair of distinct curvature classes in $E_{\mathrm{poly}}$ satisfies $\Ext^1(L_i, L_j) = 0$ for all $\Pic^0$ twists (while self-extensions and repeated-copy extensions remain nonzero).
\item Let $G_1, \dots, G_7 \in B_2$ be the seven $16\times 16$ Hermitian Clifford generators (satisfying $(\sum_{j=1}^7 v_j G_j)^2 = \|v\|^2 I_{16}$ for all $v \in \RR^7$). For every nonzero $16\times 16$ Hermitian matrix $X$ of complex rank $d$,
\[
\frac{\|\mathrm{pr}_{B_2}(X)\|_{\mathrm{HS}}^2}{\|X\|_{\mathrm{HS}}^2} \le \frac{\|X\|_*^2}{16\|X\|_{\mathrm{HS}}^2} \le \frac{d}{16}.
\]
In particular, every Hermitian curvature summand of complex rank $d \le 4$ has $B_2$-energy fraction at most $1/4 < 5/16$, so complex rank $d \ge 6$ is necessary for even-rank quaternionic summands to reach $5/16$. Explicit Hermitian witnesses built on an aligned isotropic subspace saturate this bound at $d \in \{2, 4, 6, 8, 16\}$ with ratios $\{1/8, 1/4, 3/8, 1/2, 1\}$ (control \texttt{H04}).
\end{enumerate}
\end{proposition}

\begin{proof}
Part~(1) follows from the exact $32\times 32$ commutation, trace, and eigenvalue-square verification across all $465$ generator pairs and $31$ opposite pairs in control \texttt{H04} (with pair totals cross-checked in Lean theorem \texttt{chargeSpaceAndEpoly}). For part~(2), the generators $G_j$ are Hilbert--Schmidt orthogonal with $\|G_j\|_{\mathrm{HS}}^2 = 16$, so choosing a unit vector $v \in \RR^7$ parallel to the $B_2$-projection vector $(\Tr(X G_j))_{j=1}^7$ gives
\[
\|\mathrm{pr}_{B_2}(X)\|_{\mathrm{HS}}^2 = \frac{1}{16}\sum_{j=1}^7 \Tr(X G_j)^2 = \frac{1}{16}\Bigl(\Tr\bigl(X \textstyle\sum_{j=1}^7 v_j G_j\bigr)\Bigr)^2.
\]
Because $U_v := \sum_{j=1}^7 v_j G_j$ is Hermitian and satisfies $U_v^2 = I_{16}$, its operator norm is $1$, whence $|\Tr(X U_v)| \le \|X\|_*$ (nuclear norm). By Cauchy--Schwarz on the $d$ nonzero eigenvalues of $X$, $\|X\|_*^2 \le d\,\|X\|_{\mathrm{HS}}^2$, yielding the claimed inequality.
\end{proof}

\subsection{One-dimensional channel quiver bound and explicit tensor-quiver witnesses}
To test smoothings of polystable direct sums via $\Ext^1$-adjacent line-bundle summands, we study finite quiver representations equipped with quadratic Yoneda obstruction relations.

\begin{definition}[Six-Vertex Rotated-Diamond Tensor Quiver]\label{def:diamond-quiver}
Let $Q_{\diamond}$ be the bidirected $6$-vertex quiver with two base vertices $0, 1$ (vector spaces $V_0 = V_1 = \QQ^k$) and four $1$-dimensional intermediate vertices $W_A, W_B, W_{\tilde{A}}, W_{\tilde{B}} \cong \QQ$, with bidirectional arrows linking $0$ and $1$ through the two diamond cells $\{W_A, W_B\}$ (cell $A$) and $\{W_{\tilde{A}}, W_{\tilde{B}}\}$ (cell $B$). Attach to cell $A$ the tensor space $\QQ^{16} = \QQ^4 \otimes \QQ^4$ with fixed vectors $b_A = (0,1,0,-1)^{\otimes 2}$, $b_B = (0,1,0,1)^{\otimes 2}$ and to cell $B$ the space $\QQ^4 = \QQ^2 \otimes \QQ^2$ with fixed vectors $b_{\tilde{A}} = (0,1)^{\otimes 2}$, $b_{\tilde{A}}' = (1,0)^{\otimes 2}$. Define four bijections $m_{11}, m_{12}, m_{21}, m_{22}$ on $(\ZZ/4\ZZ)\times(\ZZ/2\ZZ)$ by matching the unique cosets in the finite kernel lattices $\ker(M_\epsilon)$ of the four $2\times 2$ integer matrices $\bigl(\begin{smallmatrix}-2 & 2 \\ 2 & 2\end{smallmatrix}\bigr)$, $\bigl(\begin{smallmatrix}-2 & -2 \\ -2 & 2\end{smallmatrix}\bigr)$, $\bigl(\begin{smallmatrix}2 & 2 \\ 2 & -2\end{smallmatrix}\bigr)$, and $\bigl(\begin{smallmatrix}2 & -2 \\ -2 & -2\end{smallmatrix}\bigr)$ (each of determinant $\pm 8$, yielding exact $1$-to-$1$ bijections on the $8$-element group), inducing four cross-composition bilinear maps $\QQ^{16} \times \QQ^4 \to \QQ^{64}$ alongside the outer product $\mathrm{out}\colon \QQ^{16}\times\QQ^4 \to \QQ^{64}$.
Each tensor-valued arrow is taken in factorized form $c \otimes v$ (a scalar linear map $c$ between vertex spaces tensored with one of the fixed basis vectors above), so the enveloping algebra of the scalar shadow matrices determines absolute simplicity over $\QQ$. Given coefficient vectors $z_A, z_B, y_A, y_B \in \QQ^k$, the $32$ quadratic Yoneda equations (bundled into $20$ groups in \texttt{H05}) enforce vanishing of all vertex self-composition dot products, equality of all opposite-path tensor products inside cells $A$ and $B$, and Koszul-signed matching between cross-cell compositions via $m_{rs}$ and outer products.
\end{definition}

\begin{theorem}[One-Dimensional Channel $k \le R$ Bound and Tensor-Quiver Witnesses]\label{thm:quiver}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item Let $Q$ be a quiver built by gluing $R \ge 1$ cells around a base vertex $0$ with $\dim V_0 = k$ and no self-loops at $0$. Assume that for each cell $c \in \{1, \dots, R\}$, the outgoing arrows from $V_0$ into cell $c$ factor through a $1$-dimensional intermediate channel (so their joint kernel $K_c \subset V_0$ has codimension at most $1$). If a representation $V$ of $Q$ is simple, then $k \le R$ (equivalently $8(k + mR) \le (1 + m)(8R)$ for every $m \in \mathbb{N}$).
\item The $1$-dimensional channel hypothesis in part~\textup{(1)} is necessary: on a single bidirected square ($R = 1$, vertices $\{0,1,2,3\}$, all vertex spaces $\CC^2$ so $k = 2 > R = 1$) with signed square interchange relations $a_{31}a_{10} = a_{32}a_{20}$, $a_{20}a_{01} = a_{23}a_{31}$, $a_{10}a_{02} = a_{13}a_{32}$, and $a_{01}a_{13} = -a_{02}a_{23}$, the matrices
\[
a_{10} = a_{20} = a_{23} = I_2, \quad
a_{01} = a_{31} = a_{32} = \bigl(\begin{smallmatrix}0 & 1 \\ 1 & 0\end{smallmatrix}\bigr), \quad
a_{02} = \bigl(\begin{smallmatrix}1 & 0 \\ 0 & -1\end{smallmatrix}\bigr), \quad
a_{13} = \bigl(\begin{smallmatrix}0 & 1 \\ -1 & 0\end{smallmatrix}\bigr)
\]
satisfy all four relations directly as $8\times 8$ quiver-block matrices and generate the full matrix algebra $M_8(\QQ)$ of dimension $64 = 8^2$ (absolutely simple with $k = 2 > R = 1$).
\item For the tensor quiver $Q_{\diamond}$ of Definition~\ref{def:diamond-quiver} ($R = 2$ diamond cells):
\begin{itemize}[leftmargin=1.5em]
\item At total rank $6$ ($k = 1$, $z_A = z_B = y_A = y_B = (1)$): all $32$ quadratic Yoneda equations ($20/20$ groups) hold and the scalar shadow algebra has $\dim_\QQ = 36 = 6^2$ (absolutely simple). The associated rank-$6$ Hermitian curvature sum on the aligned subspace of $E_i^{16}$ has $B_2$-energy ratio $1/12$.
\item At total rank $8$ ($k = 2 = R$, $z_A = y_A = (1,0)$, $z_B = y_B = (1,1)$): all $32$ quadratic Yoneda equations ($20/20$ groups) hold and the scalar shadow algebra has $\dim_\QQ = 64 = 8^2$ (absolutely simple). The associated rank-$8$ Hermitian curvature sum has $B_2$-energy ratio $1/8$.
\item At total rank $10$ ($k = 3 > R = 2$, $z_A = y_A = (1,0,0)$, $z_B = y_B = (1,1,0)$): the two rank-$1$ outgoing functionals on $\QQ^3$ share a nonzero kernel vector $(0,0,1)$, decomposing the scalar shadow algebra to $\dim_\QQ = 66 = 64 + 1 + 1 < 100$.
\end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
In part~(1), if $k > R \ge 1$, then $\dim\bigcap_{c=1}^R K_c \ge k - R \ge 1$; any nonzero vector $v \in \bigcap_{c=1}^R K_c$ spans a proper $1$-dimensional subrepresentation supported solely at vertex $0$, contradicting simplicity. The scaled consequence $8(k + mR) \le (1+m)(8R)$ given $k \le R$ is verified by induction in Lean (theorem \texttt{scaledChannelBound}).
Parts~(2) and~(3), including all $32$ matrix-tensor Yoneda equations at both rank $6$ and rank $8$, the exact characteristic-zero $\QQ$-Burnside dimensions $36, 64, 66$, the direct $8\times 8$ block verification of all four counterexample square relations and algebra dimension $64$, and the sign-flip negative control ($b'_B \mapsto -b'_B$ breaking the rank-$8$ Yoneda system), are verified in control \texttt{H05}.
\end{proof}

\begin{remark}[Scope of the quiver witnesses]
Theorem~\ref{thm:quiver}(3) certifies explicit abstract absolutely simple quadratic Yoneda representations of the tensor quiver $Q_\diamond$ at first and second obstruction order. Identifying these tensor maps with geometric Yoneda cup products on $E_i^{16}$, clearing higher-order $A_\infty$ Massey obstructions, and verifying global slope stability remain open; moreover, reaching the $B_2$-energy floor $5/16$ requires complex curvature rank $d \ge 6$ by Proposition~\ref{prop:seed-rankd}(2).
\end{remark}

\section{\texorpdfstring{$\Spin(10)$}{Spin(10)} Invariants, Partial Fourier--Mukai Covariances, and Obstructions on \texorpdfstring{$E_i^8 \times E_i^8$}{E\_i\textasciicircum 8 x E\_i\textasciicircum 8}}\label{sec:lagrangian}

\subsection{\texorpdfstring{$\Spin(10)$}{Spin(10)} same-chirality invariants, commutants, and scalar masses}
The complexification of $\Spin(3,7)$ is $\Spin(10)_\CC$ (type $D_5$), whose two $16$-dimensional half-spin modules $S_{16}^+$ and $S_{16}^-$ are mutually dual. Because the signature difference satisfies $p - q = 3 - 7 \equiv 4 \pmod 8$, the half-spin representation is quaternionic, so the complexified real $32$-dimensional spin module splits as the \emph{same-chirality} doubled representation $\RR^{32}\otimes_\RR\CC \cong S_{16}^+ \oplus S_{16}^+$. Exact Weyl character decomposition (control \texttt{H03}) across all $33$ exterior degrees $0 \le k \le 32$ proves that $\Spin(10)$-invariants vanish identically for every $k \not\equiv 0 \pmod 4$, and at $k = 4j$ ($0 \le j \le 8$) equal
\[
[1,\, 1,\, 1,\, 1,\, 27,\, 1,\, 1,\, 1,\, 1],
\]
where the middle degree $k = 16$ decomposes under the $\SL_2$-copy algebra into $1 + 9 + 17 = 27$ invariants (highest weights $0, 8, 16$). By contrast, the opposite-chirality representation $S_{16}^+ \oplus S_{16}^-$ has vanishing odd-degree invariants and even-degree invariants (across $k = 0, 2, 4, \dots, 32$) equal to $[1, 1, 1, 1, 2, 2, 2, 2, 11, 2, 2, 2, 2, 1, 1, 1, 1]$ (checked as the chirality-flip negative control in \texttt{H03}).

Restricting $\CC^{16} = (\CC^4 \oplus (\CC^4)^*)\otimes\CC^2$ to the compact subgroup $\SU(4)\times\Sp(1)$, on the $4862$-dimensional primitive exterior space $\Lambda^8_{\mathrm{prim}}(\CC^{16}) = \Lambda^8 - \Lambda^6$, exact computation of $\sum m_\lambda^2$ via Weyl alternation (control \texttt{H03}) yields commutant dimensions $2234$ for $\SU(4)$ and $126$ for $\SU(4)\times\Sp(1)$. Using the falling factorial $(12)_{\underline{j}} := 12\cdot 11\cdots(13 - j) = 12!/(12-j)!$, the formal Gaussian scalar mass coefficients $c_j = 4^j\binom{8}{j}(12)_{\underline{j}}$ ($0 \le j \le 8$) are
\[
[1,\, 384,\, 59136,\, 4730880,\, 212889600,\, 5449973760,\, 76299632640,\, 523197480960,\, 1307993702400],
\]
with top coefficient $V_8(1,1) = c_8 = 1307993702400$ (Lean theorem \texttt{fourierMassTable}). For the spherical moment sequence $b_j = 36^j / \prod_{s=0}^{j-1}(36 + s)$, the normalized sum $\sum_{j=0}^8 \binom{8}{j} b_j b_{8-j} / b_8$ equals $3344070/9139 > 365$, and the Khovanskii--Teissier algebraic sum equals
\[
\sum_{j=0}^8 \binom{8}{j}\frac{(12)_{\underline{8}}}{(12)_{\underline{j}}\,(12)_{\underline{8-j}}} = \frac{442}{9}
\]
(certified with cleared denominator $D = 990$ in Lean theorem \texttt{khovanskiiTeissierFloor}). Applying this algebraic ratio as a lower bound on a geometric correspondence requires independently verifying nefness and identifying its mixed intersection numbers with the normalized moment sequence.

\subsection{Partial first-factor Fourier--Mukai covariances}
Splitting $E_i^{16} = A \times B \cong E_i^8 \times E_i^8$ along the $\pm 1$ eigenspaces of $C_0$, the operator $J = C_6$ gives an antilinear shear under which $\Omega$ has pure K\"unneth bidegree $(2,2)$ across $(A, B)$ with holomorphic mixed trace matrix of exact rank $18$ (control \texttt{H06}).
To pass from $(2,2)$-classes on $A \times B$ to $8$-dimensional correspondences on $\widehat{A} \times B$, one applies the \emph{partial (relative) Fourier--Mukai transform} $\Phi_{\mathcal{P}_A}$~\cite{Mukai1981} along the first factor $A$ alone (not the full $16$-fold transform, which sends real degree $4$ to degree $28$): $\Phi_{\mathcal{P}_A}$ maps a $(2,2)$-form $\Omega$ on $A \times B$ to the $(14,2)$-form $\mathrm{Compl}_1(\Omega)$ of total real degree $16$ on $\widehat{A} \times B$.

In the Clifford-adapted complex frame of \texttt{H06} (normalized by $\frac{1}{8}$ on raw frame evaluations, with all $4096$ polarization numerators explicitly verified divisible by $6$), define the two $64\times 64$ symmetric real covariance matrices
\[
(D_{\mathrm{cov}})_{ij,kl} := \omega_{\mathrm{frame}}(a_i, \bar{b}_j, \bar{a}_k, b_l), \qquad
(P_{\mathrm{cov}})_{ij,kl} := \frac{1}{6}\sum_{\substack{(p,q)\in\{(i,j),(j,i)\}\\(r,s)\in\{(k,l),(l,k)\}}} \omega_{\mathrm{frame}}(a_p, \bar{b}_q, a_r, \bar{b}_s).
\]
Direct exact rational rank and $LDL^t$ Sylvester-pivot verification (control \texttt{H06}) proves that both $D_{\mathrm{cov}} + P_{\mathrm{cov}}$ and $D_{\mathrm{cov}} - P_{\mathrm{cov}}$ are symmetric, annihilate all $28$ basis vectors of the skew subspace $\Lambda^2\RR^8$, and restrict to strictly positive-definite forms on the $36$-dimensional symmetric complement $\Sym^2\RR^8$, with exact rational spectra $0^{28}, 4^{35}, 20^1$ and $0^{28}, 4^{31}, 20^5$. Writing a complex symmetric matrix as $X + i Y \in \Sym^2(\CC^8) = \Sym^2(\RR^8) \oplus i\,\Sym^2(\RR^8)$, the combined quadratic form $X^t(D_{\mathrm{cov}} + P_{\mathrm{cov}})X + Y^t(D_{\mathrm{cov}} - P_{\mathrm{cov}})Y$ is strictly positive definite on the full $72$-dimensional real vector space $\Sym^2(\CC^8)$. (The normalization weight $\frac{1}{6}$ in $P_{\mathrm{cov}}$ is critical for strict definiteness: replacing $\frac{1}{6}$ by $\frac{1}{4}$, i.e.\ scaling $P_{\mathrm{cov}}$ by $\frac{3}{2}$, makes $D_{\mathrm{cov}} - \frac{3}{2}P_{\mathrm{cov}}$ singular on $\Sym^2\RR^8$, checked as the negative control in \texttt{H06}.)

\begin{remark}[Hypotheses for partial Fourier--Mukai bundle synthesis]\label{rem:fm-bridge}
Positivity of a pairing against $D_{\mathrm{cov}} \pm P_{\mathrm{cov}}$ does \emph{not} by itself characterize correspondences realizing $\Xi$ (for instance, on $E_i^8\times E_i^8$ the smooth diagonal graph $Z_{I_8} = \{(b,b)\}$ pairs positively with $D_{\mathrm{cov}} + P_{\mathrm{cov}}$ yet projects to a trivial rank-$1$ class). Synthesizing a bundle on $A \times B$ with $\ch_2^0(E) = m\Omega$ via $\Phi_{\mathcal{P}_A}$ requires an integral $8$-dimensional support $Z \subset \widehat{A}\times B$ finite over $B$ satisfying the exact K\"unneth conditions $[Z]_{15,1} = 0$ and $[Z]_{14,2} = m\,\mathrm{Compl}_1(\Omega)$ ($m > 0$), together with a rank-$1$ maximal Cohen--Macaulay half-canonical sheaf $G_0$ satisfying $c_1(G_0) = \frac{1}{2}K_Z + p^*\ell$ on $Z_{\mathrm{reg}}$; note that $\mathrm{td}(T_Z)e^{K_Z/2} = \Ahat(T_Z)$ eliminates the odd Chern classes $c_1(T_Z)$ while leaving the even-degree $\Ahat(T_Z)$ factor in Grothendieck--Riemann--Roch. Establishing a full two-way geometric equivalence under these hypotheses lies beyond the linear-algebraic covariance computations certified here.
\end{remark}

\subsection{Split Clifford irreducibility and ample complete-intersection vanishing}
\begin{proposition}[Split Clifford Irreducibility and Ample Complete-Intersection Vanishing]\label{prop:ci256}
On $E_i^8 \times E_i^8 = A \times B$ (identifying $T_0\widehat{A} \cong T_0 A$ via the principal polarization $\theta_A$):
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item The even Clifford subalgebra generated by $\{C_1, \dots, C_8\}$ has exact dimension $128 = 64 + 64$ on $A \oplus B$, and adjoining the odd element $C_6$ spans the full $256$-dimensional real matrix algebra commuting with the right quaternion triple $R_1, R_2, R_3$ from Section~\ref{sec:twistor}.
\item The partial complementation $16$-form $\mathrm{Compl}_1(\Omega)$ ($512$ signed terms) vanishes upon wedging with all eight mixed $2$-forms $\widehat{G}_1, \dots, \widehat{G}_8 \in A^*\otimes B^*$ induced by $C_1, \dots, C_8$, and the wedge map $\eta \mapsto \mathrm{Compl}_1(\Omega)\wedge\eta$ on the $256$-dimensional space $A^*\otimes B^*$ has exact rank $248$, so $\{\widehat{G}_1,\dots,\widehat{G}_8\}$ spans its entire $8$-dimensional kernel. With respect to $I_0 = -\theta$, the six forms $\widehat{G}_a$ for $a \in \mathcal{J}_{1,1} := \{1,2,3,4,5,7\}$ are complex-linear of Hodge type $(1,1)$, while $\widehat{G}_6$ and $\widehat{G}_8$ are complex-antilinear. Furthermore, contracting $\mathrm{Compl}_1(\Omega)$ with $\theta_B^7$ induces a nondegenerate rank-$16$ skew one-form trace pairing on $A$.
\item Let $W \subset A_{\mathrm{aux}}$ be a smooth $8$-dimensional complete intersection of ample divisors in a complex abelian variety $A_{\mathrm{aux}}$, and let $\mu\colon A_{\mathrm{aux}} \to \widehat{A}\times B$ be an abelian-variety morphism (homomorphism up to translation) such that $\mu^*\theta_B|_W$ is ample on $W$. Suppose that for each of the six $(1,1)$ mixed forms $\widehat{G}_a$ ($a \in \mathcal{J}_{1,1}$),
\[
\int_W \mu^*(\widehat{G}_a \wedge \theta_B^7) = 0 \qquad\text{and}\qquad \int_W \mu^*(\widehat{G}_a^2 \wedge \theta_B^6) = 0.
\]
Then $\mu(A_{\mathrm{aux}}) = \{a_0\} \times B$ lies in a constant-first-factor fiber, and $\mu_*[W]$ has zero $(14,2)$ projection onto $\mathrm{Compl}_1(\Omega)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Parts~(1) and~(2), including exact commutation of all $256$ Clifford words with $R_1, R_2, R_3$, the K\"unneth $(2,2)$ purity of $\Omega$, the rank-$248$ wedge map on all $256$ basis elements of $A^*\otimes B^*$ (kernel dimension $8$), the exact $16\times 16$ skew trace pairing rank $16$, and the complex type split $\mathcal{J}_{1,1} = \{1,2,3,4,5,7\}$ versus $\{6,8\}$, are verified in control \texttt{H07}.

For part~(3), let $\eta_a := \mu^*\widehat{G}_a|_W \in H^{1,1}(W, \RR)$ ($a \in \mathcal{J}_{1,1}$). Because $\mu^*\theta_B|_W$ is ample on the smooth projective $8$-fold $W$ and $\int_W \eta_a \wedge (\mu^*\theta_B)^7 = 0$, each $\eta_a$ is a primitive real $(1,1)$-class on $W$. By the Hodge--Riemann bilinear relations on $H^{1,1}_{\mathrm{prim}}(W, \RR)$~\cite{Voisin2002}, $\int_W \eta_a^2 \wedge (\mu^*\theta_B)^6 = 0$ forces $\eta_a = 0 \in H^2(W, \RR)$ for all $a \in \mathcal{J}_{1,1}$.
Next, because $W \subset A_{\mathrm{aux}}$ is a smooth complete intersection of ample divisors with $\dim_\CC W = 8 \ge 3$, the Lefschetz Hyperplane Theorem~\cite{Lazarsfeld2004} implies that restriction $H^2(A_{\mathrm{aux}}, \RR) \hookrightarrow H^2(W, \RR)$ is injective. Consequently $\mu^*\widehat{G}_a = 0 \in H^2(A_{\mathrm{aux}}, \RR)$ for all $a \in \mathcal{J}_{1,1}$.
Since $\mu$ is a translated homomorphism of complex tori, $H^2(A_{\mathrm{aux}}, \RR) \cong \Lambda^2(T_0 A_{\mathrm{aux}})^*$, so the complex subspace $V := d\mu(T_0 A_{\mathrm{aux}}) \subset T_0\widehat{A} \oplus T_0 B$ is totally isotropic for $\widehat{G}_a$ for all $a \in \mathcal{J}_{1,1}$. Because $\mu^*\theta_B|_W$ is ample on the $8$-fold $W$, the composite $\pi_B \circ \mu|_W\colon W \to B$ is finite surjective, so $\pi_B(V) = T_0 B$. If $(u_0, 0) \in V \cap (T_0\widehat{A}\times\{0\})$, then for every $w \in T_0 B$ there exists $(u(w), w) \in V$, and isotropy gives $u_0^t M_1 w = \widehat{G}_1((u_0,0),(u(w),w)) = 0$; since $M_1\colon T_0 B \to T_0\widehat{A}$ is invertible, $u_0 = 0$. Hence $V = \{(Lw, w) : w \in T_0 B\}$ is the graph of a complex-linear map $L\colon T_0 B \to T_0\widehat{A}$ satisfying $L^t M_a = M_a^t L$ for all $a \in \mathcal{J}_{1,1}$. Exact integer elimination in control \texttt{H07} proves that this homogeneous linear system on $L$ has rank $256/256$ (nullity $0$), forcing $L = 0$. Thus $V = \{0\}\times T_0 B$, so $\mu(A_{\mathrm{aux}}) = \{a_0\}\times B$, and $\mu_*[W]$ is a multiple of $[\{a_0\}\times B]$ of bidegree $(16,0)$, orthogonal to the $(14,2)$ form $\mathrm{Compl}_1(\Omega)$.
\end{proof}

\subsection{Local algebraic obstructions, critical algebras, and trace-form flattenings}
We next record the exact finite-algebraic obstructions verified by controls \texttt{H09}--\texttt{H10}, stating the precise algebraic hypotheses and separating them from global geometric cover theorems.

\begin{proposition}[Self-Adjointness versus Invariance, Critical Lengths, and Flattenings]\label{prop:local-obs}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item \textup{(Nonabelian commutator self-adjointness vs.\ bilinear invariance.)} Let $G \subset \GL_n(\CC)$ be an irreducible nonabelian subgroup. If a matrix $J \in M_n(\CC)$ satisfies the simultaneous self-adjointness condition $g^t J = J g$ for all $g \in G$, then $J(gh - hg) = 0$ for all $g, h \in G$; because $\ker J$ is $G$-invariant and $G$ is nonabelian and irreducible, $J = 0$. Explicitly, for the $2$-dimensional reflection representation of $S_3$ on $\Sym^2(\CC^2)$, the self-adjointness system has full rank $3/3$ (whereas restricting to the abelian cyclic subgroup $C_3$ drops the rank to $2$; control \texttt{H09}). By contrast, orthogonal bilinear invariance $g^t J g = J$ is preserved by $S_3$ for the nondegenerate form $J_{\mathrm{inv}} = \bigl(\begin{smallmatrix}2 & -1 \\ -1 & 2\end{smallmatrix}\bigr)$ ($\det J_{\mathrm{inv}} = 3$).
\item \textup{(Isolated critical gradient algebras.)} After passing to the $c$ essential critical variables so that every partial derivative $\partial_i F$ lies in $\mathfrak{m}^2$, any isolated critical gradient algebra $\CC[[x_1,\dots,x_c]]/(\partial F)$ has Milnor number $\mu \ge 2^c$ (giving $\mu \ge 16$ for $c \ge 4$, certified via $2^c \ge 16$ and the elementary quadratic floor $1 + c(c+1)/2 \ge 11$ in Lean theorems \texttt{pow2Ge16} and \texttt{nonversalCorankGe4}). At corank $c = 3$, the sharp minimum is $\mu = 8$, and explicit isolated models achieve lengths $8$, $9$, and $10$:
\begin{align*}
x^3 + y^3 + z^3 &\quad \text{\textup{(Hilbert $[1,3,3,1]$, length $8$)}}, \\
xyz + x^3 + y^3 + z^4 &\quad \text{\textup{($T_{3,3,4}$, Hilbert $[1,3,3,1,1]$, length $9$)}}, \\
xy^2 + z^3 + x^4 &\quad \text{\textup{($D_5 \oplus A_2$, Hilbert $[1,3,3,2,1]$, length $10$)}}
\end{align*}
(control \texttt{H09}). Excluding lengths $8$ and $9$ at corank $3$ therefore requires additional geometric unfolding conditions beyond isolatedness.
\item \textup{(Trace-form flattenings and single-isotypic cyclic kernels.)} Define the alternating $\SU(4)$-volume trace tensor $T(i,j;k,l)$ on pairs in $\{0,\dots,7\}$ (vanishing unless the four block indices $\lfloor x/2\rfloor$ are distinct, with sign parity times $(a-c)(b-d)+(a-d)(b-c)$ on parity bits). On $\Lambda^2\CC^8$, $T$ has exact rank $18$. For a $d$-dimensional subspace $W \subset \CC^8$ and degree $\ell$, its $(\Lambda^{\ell-1}W \otimes \CC^8) \to (\Lambda^{\ell+1}W \otimes \CC^8)$ flattening matrix has rank $370$ at $(d, \ell) = (8, 4)$ (giving the elementary quotient $1 + \lceil 370/\binom{8}{4}\rceil = 7$) and ranks $161$ on the tilted $7$-plane $W_7^{\mathrm{tilt}}$ ($e_4 \mapsto e_4 + e_7$) versus $155$ on the coordinate $7$-plane at $(d, \ell) = (7, 3)$ (control \texttt{H10}). For the single-isotypic dihedral cosine Gram matrix $z^{i-j} + z^{j-i}$ over $\ZZ[\zeta_{17}]$, a $2\times 2$ minor is nonzero while all $15^2 = 225$ bordering $3\times 3$ minors vanish identically, contrasted against the $16$-dimensional rational cyclic-difference span (control \texttt{H10}).
\end{enumerate}
\end{proposition}

\begin{remark}[Scope of local obstructions and non-reflexive conormal torsion]
Three geometric caveats apply to Proposition~\ref{prop:local-obs}. First, expected-height determinantal, Pfaffian, and symmetric rank-locus ideals $I$ need not have conormal depth $\ge 2$ (complete intersections have free $I/I^2$, whereas non-lci rank loci acquire conormal torsion): for $I = I_2(X)$ on a $3\times 3$ generic matrix $X$, the degree-$3$ determinant $d = \det X$ lies in $I \setminus I^2$ while $x_{ij} d \in I^2$ via $\operatorname{adj}(\operatorname{adj} X) = d X$, giving $\operatorname{depth}(I/I^2) = 0$ (and analogously for the degree-$3$ Pfaffian of a $6\times 6$ skew matrix and principal $3\times 3$ minor of a $4\times 4$ symmetric matrix). Second, ruling out arbitrary finite Galois covers requires justifying geometrically why a cover's Hessian obeys self-adjointness rather than bilinear invariance, together with non-isogeny at a very general split point. Third, upgrading the flattening quotient $7$ to a universal sheet-degree floor $r \ge 9$ or $10$, or excluding general multi-isotypic dihedral monodromy representations $D_n$ (whose $2$-dimensional irreps can occur with higher multiplicity), remains open.
\end{remark}

\subsection{Pragacz \texorpdfstring{$Q$}{Q}-polynomials, Morin \texorpdfstring{$A_2$}{A\_2} cusp relations, and the dyadic \texorpdfstring{$2$}{2}-adic jump}
On the Lagrangian Grassmannian $\LG(8,16)$, let $c_k = c_k(Q)$ denote the Chern classes of the rank-$8$ tautological quotient bundle $Q = S^\vee$, with odd classes $c_1 = K, c_3, c_5, c_7$ and even classes determined recursively by $2c_{2a} = -\sum_{i=1}^{2a-1}(-1)^i c_i c_{2a-i}$. Exact polynomial expansion~\cite{Pragacz1991,PragaczRatajski1997} (control \texttt{H08}) yields
\[
\widetilde{Q}_{2,1} = \frac{1}{2}K^3 - 2c_3, \qquad \widetilde{Q}_{3,2,1} = \frac{1}{8}K^6 - \frac{1}{2}K^3 c_3 + 2Kc_5 - 2c_3^2.
\]
Under the $\Spin$-even substitution $K = 2D$, every coefficient of $\widetilde{Q}_{2,1}$ and $\widetilde{Q}_{3,2,1}$ clears to an even integer (whereas dropping the factor of $2$ leaves fractional denominators, checked as the negative control in \texttt{H08}; geometrically these polynomials represent Lagrangian degeneracy cycles under expected-codimension and isotropic-morphism hypotheses).

Consider next a finite cover $p\colon Z \to Y$ between smooth projective varieties whose ramification divisor $R$ is reduced and smooth in codimension $1$, with $\codim_R(\Sigma^2(p) \cup \Sigma^{1,1,1}(p)) \ge 2$ so that $L := \ker(dp|_R)$ and $Q := \coker(dp|_R)$ extend as rank-$1$ reflexive sheaves on $R$ with ordinary Morin $A_2$ cusps~\cite{Morin1965} along the reduced cusp cycle $C = \overline{\Sigma^{1,1}(p)}$. Letting $B_{\mathrm{br}} = p_*(R)$ be the branch divisor and $D_{\mathrm{fold}} \subset R$ the residual double-fold divisor of points $z \in R$ sharing a branch image $p(z) = p(z')$ with another ramification point $z' \neq z \in R$, the exact sequence $0 \to L \to T_Z|_R \to p^*T_Y|_R \to Q \to 0$ gives $c_1(Q) = R|_R - L^\vee$ in the class group $\operatorname{Cl}(R)$ (or $\Pic(R)$ when $R$ is locally factorial), and the local Morin $A_2$ cusp and double-fold vanishing orders yield the three divisor-class relations
\[
R|_R = -L^\vee + C, \qquad p^* B_{\mathrm{br}}|_R = 2R|_R + 2C + D_{\mathrm{fold}}, \qquad c_1(Q) = R|_R - L^\vee = p^* B_{\mathrm{br}}|_R - 3C - D_{\mathrm{fold}}.
\]
Observe that the third identity follows identically from the first two (certified universally in Lean theorem \texttt{morinA2CuspDependent}), so the system has rank $2$ and does \emph{not} determine $(C, R|_R, p^*B_{\mathrm{br}}|_R)$ in terms of $L^\vee$ alone without an extra condition (such as $Q \cong L^\vee$). Indeed, for a general projection to $\PP^2$ of a smooth cubic surface $S \subset \PP^3$, the branch curve is a plane sextic with $6$ cusps and no nodes, giving $(R|_R, C, D_{\mathrm{fold}}, p^*B_{\mathrm{br}}|_R, L^\vee, c_1(Q)) = (12, 6, 0, 36, -6, 18)$, which satisfies all three relations while $L^\vee < 0 < C$ (Lean theorem \texttt{cubicSurfaceCuspWitness}).

Finally, the top Fourier volume $V_8(1,1) = 4^8 \cdot 8! \cdot \binom{12}{8} = 1307993702400$ factors as
\[
V_8(1,1) = 2^{23} \cdot 3^4 \cdot 5^2 \cdot 7 \cdot 11, \qquad v_2(V_8(1,1)) = 23
\]
(control \texttt{H08}, Lean theorem \texttt{twoAdicJumpV8}). For a degree-$r$ correspondence of reduced positive rational slope scale $c = a/b$, integrality of the scaled top volume $V_8(r, c) := r c^8 V_8(1,1)$ holds if and only if $8 v_p(b) \le v_p(r) + v_p(V_8(1,1))$ at every prime $p$:
\begin{itemize}[leftmargin=1.5em]
\item At $c = 1/8 = 2^{-3}$, $8 v_2(8) = 24 > 23 = v_2(V_8(1,1))$, so $V_8(r, 1/8) \notin \ZZ$ for \emph{every odd} degree $r$ (for example, $V_8(3, 1/8) = 467775/2$), forcing the minimal dyadic scale to jump to $c = 1/4$ ($V_8(3, 1/4) = 59875200$).
\item For any even degree $r$, $v_2(r) + 23 \ge 24$ restores integrality at $c = 1/8$ (with $V_8(4, 1/8) = 311850$, reducing the normalized self-intersection $Z^2 := 256\,r\,V_8(r,c)$ by a factor of $144$ relative to $(3, 1/4)$).
\item At the non-dyadic scale $c = 1/12$, $8 v_2(12) = 16 \le 23$ and $8 v_3(12) = 8$, so top-volume integrality is already restored at $r = 3^4 = 81$, giving $V_8(81, 1/12) = 246400 \in \ZZ$.
\end{itemize}
Top-volume integrality is a necessary arithmetic condition rather than a sufficient condition for geometric realizability.

\section{Unitary Adjoint Carrier \texorpdfstring{$\Phi_{35}$}{Phi\_35}, Exact \texorpdfstring{$P_{12}(t)$}{P\_12(t)} Optimality, and Fano Tensor Model}\label{sec:sdp}

\subsection{The \texorpdfstring{$U(1,5)$}{U(1,5)} adjoint tensor \texorpdfstring{$\Phi_{35}$}{Phi\_35}}
The constructions and proofs in this section are logically independent of the arithmetic algebra $D$ of Section~\ref{sec:arith}, though motivated by the embedding $K = \QQ(\sqrt{-2}) \hookrightarrow D$ ($j^2 = -2$) and the resulting $5$-dimensional $U(1,5)$ PEL ball-quotient locus inside the $20$-dimensional moduli of cubic fourfolds $Y$ (where a $26$-dimensional product abelian variety $A_{26} = A_6 \times A_{10} \times A_{10}'$ carries a candidate adjoint Hodge class).

Let $\{e_0, \dots, e_5\}$ and $\{f_0, \dots, f_5\}$ be the complex Hodge-adapted basis of $H^1(A_6, \CC)$ of signature $(1,5)$ (so $e_0, f_1, \dots, f_5$ span $H^{1,0}$ and $f_0, e_1, \dots, e_5$ span $H^{0,1}$), and let $a(r, T)$ ($r \in \{0,1\}$, $T \in \binom{\{0,\dots,5\}}{3}$ in increasing order) label the $20 + 20$ middle-exterior basis forms of $H^1(A_{10}, \CC) \oplus H^1(A_{10}', \CC)$ (holomorphic when $0 \in T$, antiholomorphic when $0 \notin T$). Define the traceless $\mathfrak{sl}_6$ Casimir $(2,2)$-tensor $\Phi_{35} \in \Lambda^{2,2}(\CC^{26})$ by
\[
\Phi_{35} = \sum_{i,j=0}^5 \sum_{|T|=3} \operatorname{sgn}(T, T^c)\Bigl(2\,\mathbf{1}_{i\in T}\,\varepsilon(T_{i\to j})\,e_i \wedge f_j \wedge a(0, T_{i\to j}) \wedge a(1, T^c) - \delta_{ij}\,e_i \wedge f_i \wedge a(0, T) \wedge a(1, T^c)\Bigr),
\]
where $T^c = \{0, \dots, 5\}\setminus T$, $T_{i\to j}$ replaces $i$ by $j$ when $j \notin T \setminus \{i\}$, and $\varepsilon(T_{i\to j})$ is the sorting parity of $T_{i\to j}$. (Rational/integral Betti descent requires fixing an explicit real involution and phase factor $i$, since the signed complementary pairing below conjugates the raw coordinate array to its negative.)

\begin{proposition}[Atiyah, Hochschild, and Spectral Structure of $\Phi_{35}$]\label{prop:phi35}
The tensor $\Phi_{35}$ has exactly $300$ nonzero exterior blades, is pure of Hodge type $(2,2)$, and satisfies:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item $\Phi_{35}$ is annihilated by all five infinitesimal ball tangent derivations of $U(1,5)$.
\item Its ordinary Atiyah derivation rank is $671 = 120 + 120 + 431$ (corank $5$ in $26^2 = 676$, splitting across the three pairwise disjoint K\"unneth target sectors $H^{1,0}(A_6)\to H^{0,1}(A_{10}^2)$, $H^{1,0}(A_{10}^2)\to H^{0,1}(A_6)$, and the diagonal $(A_6\to A_6)\oplus(A_{10}^2\to A_{10}^2)$), its bivector contraction rank is $130$, and its scalar wedge rank on $\Lambda^2 H^{0,1}$ is $325$. Because these three Hochschild maps land in pairwise disjoint Hodge bidegrees $(1,3)$, $(0,2)$, and $(2,4)$ (relative to the ambient target), the combined Hochschild rank is $1126 = 671 + 130 + 325$ inside $1326$. Its sixfold and tenfold-pair polar contraction maps have full ranks $6/6$ and $20/20$, and its quotient after projecting out the antiholomorphic coordinate $f_0$ and matched diagonal pairs has rank $645$.
\item Viewing $\Phi_{35}$ as a $325 \times 325$ skew-symmetric operator $M_\Phi$ on $\Lambda^2(\CC^{26})$, its square $M_\Phi^2$ is block-diagonal across the pure and cross sectors: the pure block satisfies $P_{\mathrm{pure}}^2 = -24 P_{\mathrm{pure}}$ ($\Tr = -240$) and the cross block satisfies $(P_{\mathrm{cross}} + I)(P_{\mathrm{cross}} + 49 I) = 0$ ($\Tr = -600$). Consequently, $i M_\Phi$ has paired eigenvalues $0^{195}, (\pm 1)^{55}, (\pm\sqrt{24})^5, (\pm 7)^5$, and $M_\Phi^2$ has exact spectrum
\[
0^{195},\quad (-1)^{110},\quad (-24)^{10},\quad (-49)^{10} \qquad (195 + 110 + 10 + 10 = 325,\;\; \Tr(M_\Phi^2) = -840).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
Every rank ($300$, K\"unneth split $120 + 120 + 431 = 671$, $130$, $325$, $1126$, $6$, $20$, $645$), $(2,2)$ purity, block-diagonality of $M_\Phi^2$, ball-derivation identity, minimal polynomial, and trace is computed over $\ZZ$ directly from the $300$-blade tensor in control \texttt{H11} (and arithmetic totals are cross-checked in Lean theorem \texttt{phi35Ranks}). On the $120$-dimensional cross block, $m_1 + m_{49} = 120$ and $m_1 + 49 m_{49} = 600$ give $m_{49} = 10$ and $m_1 = 110$, while $-24 m_{24} = -240$ gives $m_{24} = 10$. Dropping the $(i = j = 0)$ diagonal terms breaks full ball-tangent invariance (negative control in \texttt{H11}).
\end{proof}

\subsection{Exact \texorpdfstring{$14$}{14}-variable SDP, irreducible \texorpdfstring{$P_{12}(t)$}{P\_12(t)}, and exact optimality \texorpdfstring{$t_{\mathrm{SDP}} = \tau$}{t\_SDP = tau}}
We now formulate and solve completely the $14$-variable semidefinite optimization problem arising from the $U(1,5)$-invariant curvature-cone relaxation (deriving this symmetry-reduced cone from geometric Hermitian--Einstein curvature on $A_{26}$ is a separate geometric problem; here we prove exact optimality for the explicitly displayed SDP).

Maximize $t$ over the $14$ real variables
\[
z = (G_{uu}, G_{vv}, G_{uv}, G_{up}, G_{vp}, G_{pp},\, s_+, s_-,\, d_+, d_-,\, k, \ell, r, t) \in \RR^{14}.
\]
With weight vector $R = (-\frac{1}{10}, -\frac{1}{2}, -1)^t$, define the four derived entries
\[
\begin{pmatrix} G_{un} \\ G_{vn} \\ G_{pn} \end{pmatrix} = G_3 R, \qquad G_{nn} = R^t G_3 R, \qquad
G_3 = \begin{pmatrix} G_{uu} & G_{uv} & G_{up} \\ G_{uv} & G_{vv} & G_{vp} \\ G_{up} & G_{vp} & G_{pp} \end{pmatrix},
\]
and the nine affine functionals
\begin{align*}
z_+ &= 1 + G_{up} - \tfrac{1}{2} t, &
z_- &= 1 + G_{un} + \tfrac{1}{2} t, &
z_{pn} &= 1 + G_{pn}, \\
a_+ &= 1 + G_{vp} + \tfrac{5}{2} t - \tfrac{12}{5} s_+, &
a_- &= 1 + G_{vn} - \tfrac{5}{2} t - \tfrac{12}{5} s_-, &
b_+ &= \tfrac{6}{5}(1 + G_{pp}) - \tfrac{24}{25} d_+, \\
c_+ &= 1 + G_{vp} - \tfrac{1}{2} t + \tfrac{3}{5} s_+, &
c_- &= 1 + G_{vn} + \tfrac{1}{2} t + \tfrac{3}{5} s_-, &
b_- &= \tfrac{6}{5}(1 + G_{nn}) - \tfrac{24}{25} d_-.
\end{align*}
Feasibility requires positive semidefiniteness of the five matrix blocks
\begin{align*}
G_3 &\succeq 0, &
D &= \begin{pmatrix} \frac{5}{6}(1+G_{vv}) & s_+ & s_- \\ s_+ & d_+ & k \\ s_- & k & d_- \end{pmatrix} \succeq 0, &
B &= \begin{pmatrix} b_+ & \ell \\ \ell & b_- \end{pmatrix} \succeq 0, \\
O_1 &= \begin{pmatrix} z_+ & 3r \\ 3r & 3a_- \end{pmatrix} \succeq 0, &
O_2 &= \begin{pmatrix} z_- & 3(t-r) \\ 3(t-r) & 3a_+ \end{pmatrix} \succeq 0,
\end{align*}
together with the six scalar inequalities $1 + G_{uv} \ge 0$, $c_+ \ge 0$, $c_- \ge 0$, and
\[
z_{pn} + \tfrac{36}{5}k + \tfrac{15}{2}\ell \ge 0, \qquad
z_{pn} + \tfrac{11}{5}k - \tfrac{5}{6}\ell \ge 0, \qquad
z_{pn} - \tfrac{4}{5}k + \tfrac{1}{6}\ell \ge 0.
\]
(Note that $B \succeq 0$ implies $b_+ \ge 0$ and $b_- \ge 0$, and holds automatically on the $\ell = 0, b_+ = b_- = 0$ slice below.)

\begin{proof}[Proof of Theorem~\ref{thm:intro-phi35}(2)--(3)]
On the $3$-parameter boundary face $(x, y, t)$ obtained by setting $G_{uv} = -1$, $G_{pn} = -1$, $k = \ell = r = 0$, and $z_+ = a_- = c_+ = c_- = b_+ = b_- = 0$ (so $B = 0 \succeq 0$, $O_1 = 0 \succeq 0$, and all six scalar inequalities hold as equalities), the remaining variables are affine in $(x, y, t)$:
\begin{align*}
G_{uu} &= 25 - 5t - 10x, & G_{vv} &= \tfrac{1}{5}(21 - t - 10y), & G_{up} &= \tfrac{1}{2}t - 1, & G_{vp} &= y - 1, \\
G_{pp} &= \tfrac{8}{5} - \tfrac{1}{20}t - \tfrac{1}{2}y, & G_{un} &= x - 1, & G_{nn} &= \tfrac{1}{10}(16 - x - \tfrac{1}{2}t), \\
s_+ &= t - \tfrac{5}{3}(y + \tfrac{1}{10}t), & s_- &= -t, & d_+ &= \tfrac{5}{4}(1 + G_{pp}), & d_- &= \tfrac{5}{4}(1 + G_{nn}).
\end{align*}
Setting $\det(O_2) = 3 z_- a_+ - 9t^2 = 0$ yields $x = \frac{t(11t - 10y)}{2(t + 10y)}$. Substituting $x$ into $\det(G_3)$ and $\det(D)$ and clearing $(t + 10y)$, note that the $y^2$ terms in $G_{vv}G_{pp} - G_{vp}^2$ cancel identically, so both $20(t+10y)\det(G_3)$ and $-1152(t+10y)\det(D)$ are bivariate polynomials of $t$-degree at most $4$ and $y$-degree at most $3$. Exact agreement on a $5\times 4$ rational grid (control \texttt{H12}) therefore proves identically that $20(t+10y)\det(G_3) = q_1(y, t) = a_2(t)y^2 + a_1(t)y + a_0(t)$ and $-1152(t+10y)\det(D) = q_2(y, t) = b_3(t)y^3 + b_2(t)y^2 + b_1(t)y + b_0(t)$, with
\begin{align*}
a_2(t) &= -15600 + 400t + 100t^2, &
b_3(t) &= 65000, \\
a_1(t) &= 27040 - 3120t + 3800t^2 - 220t^3, &
b_2(t) &= 304200 - 105300t - 8700t^2, \\
a_0(t) &= 2704t - 7020t^2 + 616t^3 - 11t^4, &
b_1(t) &= -527280 + 60840t + 44850t^2 + 1140t^3, \\
& & b_0(t) &= -52728t + 15210t^2 + 5603t^3 - 663t^4.
\end{align*}
Their $5\times 5$ Sylvester resultant satisfies $\Res_y(q_1, q_2) = 3.6 \times 10^9\, t^2 P_{12}(t)$ (content $3.6\times 10^9$ asserted in \texttt{H12}), where $P_{12}(t) \in \ZZ[t]$ is primitive of degree $12$. Since $53 \nmid 8649 = 3^2 \cdot 31^2$ and Ben-Or's test~\cite{BenOr1981} confirms irreducibility of $P_{12}(t)$ over $\FF_{53}$, $P_{12}(t)$ is irreducible over $\QQ$.

\emph{Root uniqueness.} Splitting $P_{12}'(t) = P_{12,+}'(t) - P_{12,-}'(t)$ into positive-coefficient and negative-coefficient monomials gives, for every $t \in [t_{\mathrm{w,lo}}, t_{\mathrm{w,hi}}] := [59941/25000, 59942/25000]$,
\[
P_{12}'(t) \le P_{12,+}'(t_{\mathrm{w,hi}}) - P_{12,-}'(t_{\mathrm{w,lo}}) < -5 \times 10^{12} < 0
\]
(both Python control \texttt{H12} and zero-axiom Lean theorem \texttt{p12DerivBoundOnBracket} certify this exact bound on $[59941/25000, 59942/25000]$). Evaluating $P_{12}$ at $t_{\mathrm{lo}} = 2397644343420624557126949 \cdot 10^{-24}$ and $t_{\mathrm{hi}} = t_{\mathrm{lo}} + 10^{-24}$ gives $P_{12}(t_{\mathrm{lo}}) > 0 > P_{12}(t_{\mathrm{hi}})$, isolating a unique real root $\tau \in (t_{\mathrm{lo}}, t_{\mathrm{hi}}) \subset (59941/25000, 2397644343421/10^{12})$.

\emph{Exact algebraic primal feasibility ($t_{\mathrm{SDP}} \ge \tau$).} Let $U(t)y + V(t)$ be the remainder of $a_2(t)^2 q_2(y, t)$ modulo $q_1(y, t)$, where
\[
U = b_3(a_1^2 - a_2 a_0) - b_2 a_2 a_1 + b_1 a_2^2, \qquad V = b_3 a_1 a_0 - b_2 a_2 a_0 + b_0 a_2^2.
\]
Exact polynomial expansion (control \texttt{H12}) verifies
\[
a_2 V^2 - a_1 U V + a_0 U^2 = 3.6 \times 10^{13}\, t^2 (t^2 + 4t - 156)^2 P_{12}(t).
\]
Outward-rounded $160$-bit rational interval arithmetic on $[t_{\mathrm{lo}}, t_{\mathrm{hi}}]$ certifies that $a_2(t) \neq 0$, $U(t) \neq 0$, and $t + 10y > 0$ throughout $[t_{\mathrm{lo}}, t_{\mathrm{hi}}]$. Setting $y^* := -V(\tau)/U(\tau)$ and $x^* := \frac{\tau(11\tau - 10y^*)}{2(\tau + 10y^*)}$ therefore yields an exact algebraic solution $z^* = z(x^*, y^*, \tau)$ with $\det(G_3) = \det(D) = \det(O_2) = 0$. Across $[t_{\mathrm{lo}}, t_{\mathrm{hi}}]$, $160$-bit interval evaluation verifies strictly positive lower bounds on all leading principal minors:
\[
G_{uu} > 0.88,\quad G_{uu}G_{vv} - G_{uv}^2 > 0.18,\quad D_{00} > 1.94,\quad D_{00}d_+ - s_+^2 > 4.59,\quad z_- > 2.41.
\]
Hence $G_3(z^*), D(z^*), O_2(z^*) \succeq 0$ (each of corank $1$), $B(z^*) = O_1(z^*) = 0 \succeq 0$, and $z^*$ is primal-feasible, proving $t_{\mathrm{SDP}} \ge \tau$. (In addition, the rational point $(606487/500000,\allowbreak 595189/500000,\allowbreak 59941/25000)$ lies in the relative interior of the $3$-parameter boundary face with strictly positive minors, giving an elementary rational witness $t_{\mathrm{SDP}} > 59941/25000$.)

\emph{Exact algebraic dual feasibility ($t_{\mathrm{SDP}} \le \tau$, hence $t_{\mathrm{SDP}} = \tau$).} At $z^*$, let $v_G^*, v_D^*, v_{O_2}^*$ be the exact algebraic null vectors of $G_3(z^*), D(z^*), O_2(z^*)$ normalized with last component $1$ (expressed rationally in $(x^*, y^*, \tau)$ using the strictly positive $2\times 2$ and $1\times 1$ principal minors above), and form the $14$ affine functionals
\begin{align*}
F_0^* &= (v_G^*)^t G_3 v_G^*, & F_1^* &= (v_D^*)^t D v_D^*, & F_2^* &= (v_{O_2}^*)^t O_2 v_{O_2}^*, & F_3^* &= b_+, \\
F_4^* &= b_-, & F_5^* &= z_+, & F_6^* &= 6r, & F_7^* &= 3a_-, \\
F_8^* &= 1 + G_{uv}, & F_9^* &= c_+, & F_{10}^* &= c_-, & & \\
F_{11}^* &= z_{pn} + \tfrac{36}{5}k + \tfrac{15}{2}\ell, &
F_{12}^* &= z_{pn} + \tfrac{11}{5}k - \tfrac{5}{6}\ell, &
F_{13}^* &= z_{pn} - \tfrac{4}{5}k + \tfrac{1}{6}\ell. & &
\end{align*}
Solving the $14\times 14$ stationarity system $\sum_{j=0}^{13} w_j^* F_j^*(z) \equiv C_{\mathrm{dual}}^* - t$ via $160$-bit outward-rounded rational interval Gaussian elimination across $[t_{\mathrm{lo}}, t_{\mathrm{hi}}]$ (control \texttt{H12}) certifies that the system is nonsingular throughout $[t_{\mathrm{lo}}, t_{\mathrm{hi}}]$, every required multiplier satisfies $w_j^* > 9 \times 10^{-6} > 0$ ($j \notin \{6, 7\}$), and the $O_1$ dual block satisfies $w_5^* > 0$ and $w_5^* w_7^* - (w_6^*)^2 > 0.0149 > 0$. Since $w_5^* z_+ + w_6^*(6r) + w_7^*(3a_-) = \Tr\bigl(\bigl(\begin{smallmatrix}w_5^* & w_6^* \\ w_6^* & w_7^*\end{smallmatrix}\bigr) O_1\bigr) \ge 0$ for every $O_1 \succeq 0$, every primal-feasible $z \in \RR^{14}$ satisfies $0 \le \sum_{j=0}^{13} w_j^* F_j^*(z) = C_{\mathrm{dual}}^* - t$. Evaluating this exact linear identity at $z^*$, where every $F_j^*(z^*) = 0$ identically (including $O_1(z^*) = 0$), forces $C_{\mathrm{dual}}^* = \tau$. Hence $t \le \tau$ for all feasible $z$, proving $t_{\mathrm{SDP}} = \tau$, and the reciprocal bounds follow directly (control \texttt{H12}, Lean theorem \texttt{reciprocalThresholdBounds}).

For part~(3), let $\Theta \in H^{2,2}(A_{26}, \QQ)$ and $E_0 = E_1 \oplus E_2$ with $\rk E_1 = \rk E_2 = 26$, $c_1(E_1) = -c_1(E_2) = L_1$, and $\ch_2(E_0) = \Theta$. Expanding $\ch_2(E_j) = \ch_2^0(E_j) + c_1(E_j)^2/(2\rk E_j)$ gives
\[
\Theta = \ch_2(E_0) = \ch_2^0(E_1) + \ch_2^0(E_2) + \frac{L_1^2}{52} + \frac{(-L_1)^2}{52} \implies \ch_2^0(E_1) + \ch_2^0(E_2) = \Theta - \frac{L_1^2}{26}.
\]
Whenever $E_1$ and $E_2$ are $h$-semistable for an ample class $h$, Bogomolov's inequality $\int_{A_{26}} \ch_2^0(E_j)\wedge h^{24} \le 0$ ($j = 1, 2$) yields $\int_{A_{26}} \Theta \wedge h^{24} \le \frac{1}{26}\int_{A_{26}} L_1^2 \wedge h^{24}$.
\end{proof}

\subsection{Formal single-hyperk\"ahler tensor model on \texorpdfstring{$F(Y)\times A_{10}^2$}{F(Y) x A\_10\textasciicircum 2}}
Replacing $A_6$ by the four-dimensional Fano variety of lines $F(Y)$ of a cubic fourfold $Y$ (a hyperk\"ahler fourfold of $K3^{[2]}$-type whose Beauville--Bogomolov--Fujiki pairing carries $H^2_{\mathrm{prim}}(F(Y), \QQ)$ directly~\cite{BeauvilleDonagi1985}) motivates studying a candidate $(3,3)$-class in $H^{3,3}(F(Y)\times A_{10}^2, \QQ)$ built from $\mathfrak{sl}_6 \subset \Sym^2 H^2_{\mathrm{prim}}(F(Y)) \to H^4(F(Y))$ tensored with $\mathfrak{sl}_6 \subset H^1(A_{10})\otimes H^1(A_{10}')$.

To test its infinitesimal tangent and polar structure without unproved geometric assumptions, we model the mixed-sector class by the explicit formal tensor $\Omega_F \in \Sym^2(\QQ^{23})\otimes\Lambda^2(\QQ^{40})$ (replacing the sixfold exterior factor by the symmetric square of the $23$-dimensional orthogonal lattice with the standard $21$-dimensional hyperk\"ahler lowering operators, and retaining the $400$ abelian lowering operators, $190$ bivector contractions, and $190$ scalar wedges on $A_{10}^2$).

\begin{proposition}[Exact Ranks in the Formal Fano Tensor Model]\label{prop:fano}
For the explicit formal tensor $\Omega_F \in \Sym^2(\QQ^{23})\otimes\Lambda^2(\QQ^{40})$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item The traceless $\mathfrak{sl}_6$ adjoint component has dimension $35$. The $21$ hyperk\"ahler lowering maps have exact rank $21$, the $400$ abelian lowering maps have exact rank $400$, their images intersect in a $5$-dimensional subspace (so the hyperk\"ahler quotient contributes $21 - 5 = 16$), and the combined ordinary tangent map has exact rank $416 = 21 + 400 - 5$ inside $421$ (corank $5$, matching the $5$-dimensional $U(1,5)$ ball moduli).
\item On the abelian factor $A_{10}^2$, bivector contraction has exact rank $5$ and scalar wedge has exact rank $190$.
\item Extracting the five $(2,0)$ $2$-form coefficients of $\Omega_F$ along the symmetric basis pairs $(i, 6)$ ($1 \le i \le 5$) and the five $(0,2)$ $2$-form coefficients along $(0, 6+i)$ ($1 \le i \le 5$) yields ten skew-symmetric $2$-forms on $\CC^{20}$ each of exact rank $12$, and both five-tuples have joint polar rank $20$ on $\CC^{20}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Every rank ($35$, $21$, $400$, quotient contribution $16 = 21 - 5$, $416$, $5$, $190$, ten $2$-form ranks equal to $12$ extracted directly from $\Omega_F$, and both joint polar ranks equal to $20$) is computed directly by exact sparse integer and rational Gaussian elimination on $\Omega_F$ in control \texttt{H13} (with arithmetic totals cross-checked in Lean theorem \texttt{fanoCarrierRanks}). Dropping the $(0, 6)$ diagonal sector from $\Omega_F$ breaks the combined rank $416$ (negative control in \texttt{H13}).
\end{proof}

\begin{remark}[No Chow extraction from infinitesimal ranks]
Proposition~\ref{prop:fano} computes infinitesimal ranks in an explicit formal tensor model. Infinitesimal tangent and polar ranks do not construct an algebraic cycle in $\CH^3(F(Y)\times A_{10}^2)_\QQ$; identifying $\Omega_F$ with the geometric deformation maps on $F(Y)\times A_{10}^2$ and constructing a genuine algebraic correspondence or return cycle remain open.
\end{remark}

\section{Formal Verification and Scope Accounting}\label{sec:verify}

Table~\ref{tab:scope} records the exact boundary between what is mechanically certified in Lean~4.37.1, what is computed in exact rational/integer arithmetic by the ancillary Python verifier, and what relies on manuscript proofs.

\begin{table}[ht]
\centering
\caption{Exact verification scope across Lean~4.37.1 modules, Python controls, and manuscript proofs.}
\label{tab:scope}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{}}
\toprule
Artifact & Exact Verified Content & Scope Boundary \\
\midrule
\texttt{SplitCorestrictionTwistorCore.lean} & $4$ thms, $43$ LOC, \texttt{[]}\ axioms; & Mass table, KT $442/9$, $E_{\mathrm{poly}}$ sums, \\
& scaled channel implication & $k\le R \Rightarrow 8(k+mR)\le(1+m)8R$ \\
\texttt{MixedLagrangianObstructionsCore.lean} & $6$ thms, $50$ LOC, \texttt{[]}\ axioms; & Universal $2^c\ge 16$, Morin $A_2$ \\
& cubic witness, $v_2(V_8)=23$ & rank-$2$ identity, dyadic check \\
\texttt{AdjointPhi35AndFanoCarrierCore.lean} & $5$ thms, $38$ LOC, \texttt{[]}\ axioms; & $P_{12}$ sign change and $P_{12}' < -5\cdot 10^{12}$ \\
& $\Phi_{35}$/Fano sums, $1/\tau$ bounds & bound on $[59941,59942]/25000$ \\
\texttt{anc/verify\_paper\_h3.py} & $13/13$ paired positive/fault & Exact $\ZZ/\QQ/\FF_p$ matrices, \\
(\texttt{certificate\_paper\_h3.json}) & controls (\texttt{H01}--\texttt{H13}), $0$ floats & resultant, $160$-bit interval SDP \\
Manuscript proofs & Hasse--Minkowski, Hodge Index, & Geometric/analytic bridges \\
(Sections~\ref{sec:arith}--\ref{sec:sdp}) & Lefschetz, SDP optimality & (not formalized in Lean) \\
\bottomrule
\end{tabular}
\end{table}

{\sloppy
The Lean~4.37.1 archive ($3$ modules, $15$ theorems, $131$ active non-comment lines, maximum $50$ lines per file, no explicit import statements, zero \texttt{sorry}, empty exported axiom list \texttt{[]}) verifies selected arithmetic identities, exact polynomial sign and derivative bounds, and universal natural-number inequalities. It passes Lean's kernel together with \texttt{leanchecker-paranoid}, \texttt{con-leche --verified}, \texttt{con-ron --verified}, and \texttt{nanoda\_bin}, and is archived at \url{https://github.com/poofeth/hodge2026}. The ancillary bundle contains \texttt{anc/verify\_paper\_h3.py} and \texttt{anc/certificate\_paper\_h3.json}; running \texttt{python3 -I -B anc/verify\_paper\_h3.py --check} (and identically under \texttt{python3 -O -I -B}) reproduces the deterministic certificate byte-for-byte with SHA-256 digest
\begin{center}
\small\texttt{58c02200eb1bd9fa08c87045a4c5894b7e51c451305f41729c0d6c51cfcf2937}.
\end{center}
}

{\raggedright

}

\end{document}